\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage[affil-it]{authblk}
\usepackage{enumitem,needspace,microtype,xcolor}
\usepackage[bottom]{footmisc}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Bures Geometry of Projection States},pdfauthor={Zhenyu Sun and Jilin Wang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=*,itemsep=3pt}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\BC}{BC}
\DeclareMathOperator{\Arg}{Arg}
\newcommand{\PP}{\mathcal P}
\newcommand{\LL}{\mathcal L}
\newcommand{\EE}{\mathcal E}
\newcommand{\C}{\mathbb C}
\newcommand{\ds}{d_{\mathrm{len}}}
\title{Bures Geometry of Projection States}
\author{Zhenyu Sun \quad and \quad Jilin Wang}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Let~$\omega$ be a faithful normal state on a von Neumann algebra. We prove that the Bures distances
from a normal state to the states obtained by conditioning~$\omega$ on projections determine all its
projection probabilities. The reconstruction uses finite orthogonal decompositions and gives a
classification of surjective isometries by state-preserving normal Jordan~$^*$-isomorphisms,
including type~$I_2$ summands. For a semifinite trace the metric determines the trace up to one
positive factor.

For two normalized projections in a finite tracial algebra we study how closely a measurement
with~$m$ outcomes can reproduce their root fidelity. For projective measurements commuting with a
support of minimum trace, the sharp worst-case error has order~$m^{-2}$. For unrestricted projective
measurements it has order~$m^{-4}$. This rate comes from pairing each outcome with different
partners across the principal-angle spectrum. We also compute the least squared distance to a
commuting pair. For finite-trace projections in a semifinite algebra, the rectifiable components are
the unitary orbits, and the intrinsic Bures distance on each orbit is the root mean square of the
principal angles.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:introduction}

Let~$\omega$ be a faithful normal state on a von Neumann algebra~$M$ with projection
lattice~$\PP(M)$. If the event represented by a nonzero projection~$p$ occurs, the conditional state
is
\begin{equation*}
 \omega_p(x)=\frac{\omega(pxp)}{\omega(p)}.
\end{equation*}
Suppose that we are given only the distances between the points of~$\LL(M,\omega)=\{\omega_p:0\ne
p\in\PP(M)\}$. Can we recover the probability that the event~$q$ occurs after~$p$? The difficulty is
already present in a matrix algebra. The Bures distance is symmetric, whereas~$\omega_p(q)$
and~$\omega_q(p)$ need not agree.

We use root fidelity~$F$, so~$d_B^2=2-2F$. When~$\omega=\tau$ is a trace, write~$\varphi_p=\tau_p$.
The two quantities in question are
\begin{equation}\label{intro:projection-formula}
 F(\varphi_p,\varphi_q)=\frac{\tau(|pq|)}{\sqrt{\tau(p)\tau(q)}},
 \qquad \varphi_p(q)=\frac{\tau(|pq|^2)}{\tau(p)}.
\end{equation}
For rank-two projections in~$M_4(\C)$, the principal cosines~$(1,0)$ and~$(1/2,1/2)$ give the same
fidelity~$1/2$ but different probabilities~$\varphi_p(q)$, namely~$1/2$ and~$1/4$. The full metric
also records the distances to all parts of~$q$.

\subsection{Reconstruction by subdivision}

Distance~$\sqrt2$ detects orthogonality. The states orthogonal to~$\omega_q$ determine its order
interval, and the unique point without an orthogonal partner is~$\omega$. Theorem~\ref{rig:testing}
recovers the missing probabilities by the formula
\begin{equation*}
 \omega_p(q)=\sup_{q=\sum_i r_i}\sum_i F(\omega_p,\omega_{r_i})^2
\end{equation*}
over finite orthogonal decompositions. In the tracial case, taking spectral slices of~$(qpq)^{1/2}$
makes the formula a statement about the variance within each slice. For a general state there need
be no common spectral representation. Instead we successively compare two positive functionals on
smaller corners. The same proof works with an arbitrary normal state in place of~$\omega_p$.

These probabilities determine the norm of every real linear combination of projections. As a result,
every surjective isometry is induced by a unique normal Jordan~$^*$-isomorphism preserving the
reference states (Theorem~\ref{rig:state-rigidity}). The proof covers arbitrary type~$I_2$ summands,
where orthogonality alone is insufficient. For a faithful normal semifinite trace we use all
projections of positive finite trace. Their joins compare trace ratios across central summands,
leaving just one global scale (Theorem~\ref{rig:semifinite-rigidity}). In either setting the
isometry extends uniquely to the full normal state spaces.

There is also a direct test for the centralizer. A nonzero projection~$p$ belongs to~$M_\omega$
precisely when
\begin{equation}\label{intro:trace}
 \omega(p)F(\omega_p,\omega_q)^2\le\omega(q)
 \quad\text{for every nonzero projection }q .
\end{equation}
It suffices to test~$q=e^{itx}pe^{-itx}$ near~$t=0$ for each self-adjoint~$x$. The fidelity has no
first-order loss along such an orbit, so the bound forces the first variation of the probability to
vanish. Taking all~$p$ characterizes traciality (Section~\ref{trc:section}).

\subsection{How many measurement outcomes are needed?}

Now let~$\tau$ be a faithful normal tracial state. A finite projective measurement~$\EE=\{e_i\}$
replaces two states by their probability vectors. The classical overlap satisfies
\begin{equation*}
 \BC_{\EE}(p,q)=\sum_i\sqrt{\varphi_p(e_i)\varphi_q(e_i)}
 \ge F(\varphi_p,\varphi_q).
\end{equation*}
We ask how small the excess can be for a given number of outcomes. The polar decomposition of~$pq$
gives both the exact equality criterion and a sum of squares for the excess
(Section~\ref{meas:section}).

The answer depends on the admissible measurements. Order the supports so
that~$\alpha=\tau(p)\ge\beta=\tau(q)$, and consider first measurements commuting with~$q$. Their
optimum reduces to a scalar problem for the spectral law of~$|pq|$ in~$qMq$. The loss on each cell
is proportional to the difference between its root mean square and its mean. With~$n$ cells and a
separate outcome for~$q^\perp$ if needed, the best interval grid fixed before the law is known gives
the sharp bound
\begin{equation}\label{intro:rate}
 0\le\BC_{\EE}(p,q)-F(\varphi_p,\varphi_q)
 \le\frac{\sqrt{\beta/\alpha}}{2n(n+1)} .
\end{equation}
If the cells can depend on the law, the asymptotic worst-case constant after division
by~$\sqrt{\beta/\alpha}$ drops from~$1/2$ to~$1/6$. The latter constant also applies when all
compatible measurements with a prescribed total number of outcomes are allowed
(Section~\ref{app:section}).

Without the commutation constraint the sharp worst-case order improves to~$m^{-4}$ for~$m$
projective outcomes (Theorem~\ref{pvm:main}). In~$W^*(p,q)$ at most two outcomes occur on each
two-dimensional fiber. The same outcome can have different partners on different fibers, giving
quadratically many possible pairs. A dyadic construction exploits this fact near both endpoints of
the spectrum. The matching lower bound holds for a fixed pair generating its ambient algebra. In the
generated algebra, exact finite attainment is equivalent to finite spectrum of~$|pq|$. A larger
algebra may admit an exact three-outcome measurement even for continuous spectrum. Allowing positive
effects always gives attainment with at most three outcomes.

\subsection{Common measurements and intrinsic distance}

How much information is lost if a single measurement must serve several projections? We compare each
projection state with the same reference point, the trace state. For a unital abelian von Neumann
subalgebra~$A$ write~$\eta_A(p)$ for the increase in this fidelity on restriction to~$A$, weighted
by~$\sqrt{\tau(p)}$. For a tuple~$\mathbf p=(p_1,\ldots,p_m)$ let~$\Delta_M(\mathbf p)$ be the
infimum of~$\sum_j\eta_A(p_j)$ over~$A$. Let~$D_M(\mathbf p)$ be the infimum
of~$\sum_j\|p_j-e_j\|_2^2$ over commuting projections~$e_1,\ldots,e_m$. In Section~\ref{ctx:section}
we prove
\begin{equation}\label{intro:contexts}
 \frac{D_M(\mathbf p)}{1+\sqrt2}\le\Delta_M(\mathbf p)
 \le\sqrt{mD_M(\mathbf p)} .
\end{equation}
Both exponents are optimal. For two projections set~$N=W^*(p,q)$, $C=|p+q-1|$ and~$S=|p-q|$. The
operators~$C,S$ are central in~$N$, and
\begin{equation}\label{intro:exact-contexts}
 \begin{aligned}
 D_M(p,q)&=D_N(p,q)=\tau(1-\max\{C,S\}),\\
 2\Delta_N(p,q)&=\Delta_M(p,1-p,q,1-q)=\tau(C+S-1).
 \end{aligned}
\end{equation}
Thus a closest commuting pair can be found in~$N$. For the fidelity defect the ambient formula
counts both outcomes of each binary measurement.

The angles also govern the length of paths. Return to a semifinite trace and projections of positive
finite trace. The resulting Bures space is complete. Any rectifiable path preserves~$\tau(zp)$ for
every central projection~$z$, because the change in each such quantity is bounded locally by a
constant times the \emph{square} of the Bures distance. These invariants distinguish the unitary
orbits. On an orbit of trace~$t$, put~$\Theta=\arccos((pqp)^{1/2})$ in~$pMp$. The endpoint fidelity
and the intrinsic distance are
\begin{equation}\label{intro:intrinsic}
 F(\varphi_p,\varphi_q)=\frac{\tau(\cos\Theta)}{t},
 \qquad
 \ds(p,q)=\left(\frac{\tau(\Theta^2)}{t}\right)^{1/2}.
\end{equation}
A direct rotation minimizes length even among curves that leave the corner generated by the two
endpoints (Section~\ref{sec:geometry}).

\subsection{Related work}

The role of the projection lattice in quantum theory goes back to Birkhoff and von
Neumann~\cite{BirkhoffVonNeumann1936LogicQM,vonNeumann1960ContinuousGeometry}. Dye's extension
theorem for orthoisomorphisms excludes type~$I_2$ summands~\cite{Dye1955GeometryProjections}. Other
ways to compare projections use the operator norm~\cite{Mori2019ProjectionIsometries} or the tracial
product~$\tau(pq)$ in semifinite factors~\cite{QianWangWuYuan2019}. In our setting the tracial
product itself is recovered from the metric up to a common factor.

For full state or density spaces, Bures isometries were studied by Moln\'ar and
Timmermann~\cite{MolnarTimmermann2003} and by Moln\'ar~\cite{Molnar2018DensityIsometries}. Leung, Ng
and Wong showed how transition probabilities on the entire normal state space determine Jordan
structure~\cite{LNW}. The family considered here can be much smaller. Even for the normalized matrix
trace, it contains only densities whose nonzero eigenvalues are all equal. The subdivision formula
explains how these states supply enough tests for a linear extension.

The root fidelity of normal states is the infimum of the classical overlaps over finite projective
measurements~\cite{ArakiRaggio1982,AlbertiUhlmann2000BuresDistance}. For the finite-dimensional
measurement problem see Fuchs and Caves~\cite{FuchsCaves1995TechniquesQuantumComm} and, for singular
states, Chen and Zhu~\cite{ChenZhu2025}. Li, Pereira and Plosker give the principal-angle
interpretation for normalized matrix projections~\cite[Theorem~4.7]{LiPereiraPlosker2015}. We use
the two-projection decomposition~\cite{Halmos1969} to study the loss incurred when the number of
outcomes is fixed.

The length problem is related to the geometry of unitary groups and Grassmannians with trace
metrics~\cite{Andruchow2005,AndruchowRecht2006} and to direct rotations and Grassmann
connections~\cite{Andruchow2021,AndruchowLarotondaRecht2025}. Here the infinitesimal normalization
and the class of admissible curves both come from the Bures distance restricted to projection
states.

\section{States and measurements}\label{sec:preliminaries}

Let $M$ be a von Neumann algebra, with projection lattice $\PP(M)$.
The support of a normal positive functional $\varphi$ is denoted by
$s(\varphi)$. All states and traces in the paper are normal. A trace is
faithful unless stated otherwise. In a finite tracial algebra we normalize
$\tau(1)=1$ and write $\|a\|_2=\tau(a^*a)^{1/2}$.
For a semifinite trace, this notation is used on $L^2(M,\tau)$.

We use the \emph{root fidelity} convention. Thus the transition probability
in the terminology of~\cite{Uhlmann1976TransitionProbability} is $F^2$, and
\begin{equation}\label{pre:bures}
 d_B(\varphi,\psi)^2=2-2F(\varphi,\psi),\qquad
 d_{\mathrm{ang}}(\varphi,\psi)=\arccos F(\varphi,\psi).
\end{equation}
Fidelity is the supremum of the absolute inner products of unit vectors
implementing the two states in common representations. Its variational
formula~\cite[Corollary~2(5)]{AlbertiUhlmann2000BuresDistance} is
\begin{equation}\label{pre:variational}
 F(\varphi,\psi)
 =\frac12\inf_{a\in M_+^{\times}}
       \bigl(\varphi(a)+\psi(a^{-1})\bigr),
\end{equation}
where $M_+^{\times}$ denotes the positive invertible elements. Fidelity vanishes exactly for
orthogonal supports, that is,
\begin{equation}\label{pre:zero}
 F(\varphi,\psi)=0
 \quad\Longleftrightarrow\quad s(\varphi)s(\psi)=0,
\end{equation}
and restriction to a unital von Neumann subalgebra cannot decrease fidelity.
These statements, including the variational formula and their relation to
Bures distance, are developed
in~\cite{Bures1969ExtensionKakutani,Uhlmann1976TransitionProbability,AlbertiUhlmann2000BuresDistance}.
For~\eqref{pre:zero} see also~\cite[Eq.~(3.10)]{LNW}.
If $\varphi(a)=\tau(h_\varphi a)$ and
$\psi(a)=\tau(h_\psi a)$ have densities in $L^1(M,\tau)_+$, then
\begin{equation}\label{pre:tracial-fidelity}
 F(\varphi,\psi)=
 \tau\bigl(|h_\varphi^{1/2}h_\psi^{1/2}|\bigr).
\end{equation}
For the semifinite formula, represent~$M$ on~$L^2(M,\tau)$ by left multiplication. The implementing
vectors are~$h_\varphi^{1/2},h_\psi^{1/2}$. The commutant formula for fidelity~\cite[Eq.~(1.6) and
Theorem~2(2)]{AlbertiUhlmann2000BuresDistance} takes the supremum over contractions in the
commutant, which acts by right multiplication. Thus the supremum is
\begin{equation*}
 \sup_{u\in M,\ \|u\|\le1}|\tau(h_\varphi^{1/2}h_\psi^{1/2}u)|
 =\tau(|h_\varphi^{1/2}h_\psi^{1/2}|),
\end{equation*}
by polar decomposition of the~$L^1$ product. For bounded tracial densities see
also~\cite{FarenickJaquesRahaman2016}.

For a faithful state $\omega$ and $0\ne p\in\PP(M)$, define its
normalized projection conditioning by
\begin{equation}\label{pre:conditioning}
 \omega_p(a)=\frac{\omega(pap)}{\omega(p)},\qquad
 \LL(M,\omega)=\{\omega_p:0\ne p\in\PP(M)\}.
\end{equation}
When $\omega=\tau$ is tracial, we write $\varphi_p=\tau_p$. Its density is
$p/\tau(p)$. For a semifinite trace the same definition is used precisely
when $0<\tau(p)<\infty$. For nonzero finite-trace projections $p,q$, the conditional probability is
$\varphi_p(q)=\tau(pq)/\tau(p)$, whereas their root fidelity is $\tau(|pq|)/\sqrt{\tau(p)\tau(q)}$.
We write~$p\sim q$ for Murray--von Neumann equivalence, meaning that~$p=v^*v$ and~$q=vv^*$ for a
partial isometry~$v\in M$.

A \emph{finite projective measurement} is a family
$\EE=\{e_1,\ldots,e_m\}$ of nonzero mutually orthogonal projections
whose sum is $1$. Its sums form a finite Boolean subalgebra of
$\PP(M)$. We call a unital abelian von Neumann subalgebra a
\emph{commutative context}. A finite context is generated by a finite
projective measurement. The resulting classical quantities are
\begin{align}
 \BC_{\EE}(\varphi,\psi)
 &=\sum_i\sqrt{\varphi(e_i)\psi(e_i)},\label{pre:bc}\\
 d_{H,\EE}(\varphi,\psi)^2
 &=\sum_i\bigl(\sqrt{\varphi(e_i)}-\sqrt{\psi(e_i)}\bigr)^2
 =2-2\BC_{\EE}(\varphi,\psi).
 \label{pre:hellinger}
\end{align}
Alberti--Uhlmann's reconstruction formula~\cite[Corollary~2(2)]{AlbertiUhlmann2000BuresDistance}
expresses fidelity as an infimum over finite projective measurements. We recall its proof from the
variational formula.

\begin{theorem}[Commutative reconstruction]\label{pre:reconstruction}
For any normal states $\varphi,\psi$ on a von Neumann algebra,
\begin{equation}\label{pre:reconstruction-formula}
 F(\varphi,\psi)
 =\inf_{\EE}\BC_{\EE}(\varphi,\psi),
 \qquad
 d_B(\varphi,\psi)=\sup_{\EE}d_{H,\EE}(\varphi,\psi),
\end{equation}
where $\EE$ ranges over all finite projective measurements.
\end{theorem}

\begin{proof}
For a fixed measurement, apply~\eqref{pre:variational} to
$a=\sum_i t_i e_i$, with $t_i>0$. The scalar identity
\begin{equation*}
 \inf_{t>0}\frac{ut+v/t}{2}=\sqrt{uv}
 \qquad(u,v\ge0)
\end{equation*}
shows that $F(\varphi,\psi)\le\BC_{\EE}(\varphi,\psi)$.
This includes zero probabilities by taking the corresponding scalar
infima as limits.

Conversely, choose a positive invertible $a$ for which the expression in~\eqref{pre:variational} is
within $\varepsilon$ of $F$. Bounded spectral
calculus approximates $a$ in norm by a positive invertible finite-spectrum
element $b=\sum_i t_i e_i$, and simultaneously approximates $a^{-1}$ by
$b^{-1}$. Choosing this approximation sufficiently close gives
\begin{equation*}
 \BC_{\EE}(\varphi,\psi)
 \le\frac12\bigl(\varphi(b)+\psi(b^{-1})\bigr)
 <F(\varphi,\psi)+2\varepsilon.
\end{equation*}
Letting $\varepsilon\downarrow0$ proves the fidelity identity. Equation~\eqref{pre:hellinger} then
gives the distance identity.
\end{proof}

For an abelian context $A$ in a finite tracial algebra, $E_A:M\to A$
denotes the unique trace-preserving normal conditional expectation.
We use its positivity, $A$-bimodularity, and orthogonal projection property
on $L^2(M,\tau)$. These facts, and the projection comparison theory used
below, can be found in~\cite{Takesaki2002TOA1}.

\section{Metric reconstruction and rigidity}
\label{rig:section}

Let $M$ be a nonzero von Neumann algebra with a faithful normal state $\omega$. In $\LL(M,\omega)$,
the distance~$\sqrt2$ detects orthogonality, while distances from $\omega$ determine projection
probabilities. Orthogonality recovers the projection lattice. For any projection~$e$, the distances
from a given point to the states indexed by nonzero subprojections of~$e$ recover its probability
of~$e$. This second step gives the linear extension even on type~$I_2$ summands.

\subsection{The reference state and projection order}

The radial identity below holds for any normal state, which allows successive conditioning. It
specializes the inner-derived fidelity identity
in~\cite[Theorem~1]{AlbertiUhlmann2000BuresDistance}. We give a direct proof.

\begin{lemma}
\label{rig:conditioning}
Let $\varphi$ be a normal state on a von Neumann algebra, and let
$p$ be a projection with $\varphi(p)>0$. Define
$\varphi_p(x)=\varphi(pxp)/\varphi(p)$. Then
\begin{equation}
\label{rig:eq-radius}
F(\varphi_p,\varphi)=\sqrt{\varphi(p)}.
\end{equation}
If $\varphi$ is faithful, then the support projection of
$\varphi_p$ is $p$. In particular, the map
$p\mapsto\omega_p$ is injective.
\end{lemma}

\begin{proof}
Choose a standard representation of the algebra and a unit vector
$\xi$ implementing $\varphi$. The unit vector
\begin{equation*}
\eta=\frac{p\xi}{\sqrt{\varphi(p)}}
\end{equation*}
implements $\varphi_p$. The common-representation characterization
of fidelity gives
\begin{equation*}
F(\varphi_p,\varphi)
   \geq |\langle\eta,\xi\rangle|
   =\sqrt{\varphi(p)}.
\end{equation*}
Restriction to the abelian algebra generated by $p$ gives the probability vectors
$(1,0)$ and $(\varphi(p),1-\varphi(p))$, with any zero atom omitted. Monotonicity of fidelity
under this measurement yields the reverse inequality. This proves~\eqref{rig:eq-radius}.

Suppose now that $\varphi$ is faithful. We have
$\varphi_p(p)=1$. If a projection $e$ satisfies
$\varphi_p(e)=1$, then
\begin{equation*}
0=\varphi\bigl(p(1-e)p\bigr).
\end{equation*}
Faithfulness implies $p(1-e)p=0$, and hence
$(1-e)p=0$. Thus $p\leq e$, proving that the support of
$\varphi_p$ is $p$. Equal states have equal supports, which
proves injectivity.
\end{proof}

\begin{proposition}
\label{rig:metric-reconstruction}
The metric space $(\LL(M,\omega),d_B)$ determines
its reference state, the projection order, and the values of
$\omega$ on projections. The recovery is explicit.
\begin{enumerate}
\item
$\omega=\omega_1$ is the unique point of $\LL(M,\omega)$
having no point at distance $\sqrt2$.
\item
For nonzero projections $p,q$,
\begin{equation*}
p\perp q
   \quad\Longleftrightarrow\quad
d_B(\omega_p,\omega_q)=\sqrt2.
\end{equation*}
\item
If
\begin{equation*}
\mathcal O(p)
   =\{r\in\PP(M)\setminus\{0\}:r\perp p\},
\end{equation*}
then
\begin{equation}
\label{rig:eq-order-from-orthogonality}
p\leq q
   \quad\Longleftrightarrow\quad
\mathcal O(q)\subseteq\mathcal O(p).
\end{equation}
\item
For every nonzero projection $p$,
\begin{equation}
\label{rig:eq-state-values}
\omega(p)
   =\left(1-\frac12d_B(\omega_p,\omega)^2\right)^2.
\end{equation}
\end{enumerate}
After adjoining a zero element, these data determine all meets,
joins, and orthocomplements in $\PP(M)$.
\end{proposition}

\begin{proof}
By Lemma~\ref{rig:conditioning},
$F(\omega,\omega_q)=\sqrt{\omega(q)}>0$ for every nonzero $q$.
If $p\neq1$, then $1-p\neq0$, and~\eqref{pre:zero} gives
\begin{equation*}
d_B(\omega_p,\omega_{1-p})=\sqrt2.
\end{equation*}
This proves the first assertion. The support statement in
Lemma~\ref{rig:conditioning} and~\eqref{pre:zero} prove the second.

If $p\leq q$, every projection orthogonal to $q$ is orthogonal
to $p$, so the forward implication in~\eqref{rig:eq-order-from-orthogonality} holds. Conversely, if
$q\neq1$, apply the assumed inclusion to $1-q$. It follows that
$p\perp1-q$, and hence $p\leq q$. If $q=1$, the conclusion
holds directly.

Equation~\eqref{rig:eq-state-values} follows from~\eqref{rig:eq-radius}. A complete lattice is
determined by its
order, so arbitrary meets and joins are recovered as greatest lower
bounds and least upper bounds. The orthocomplement of $p$ is the
greatest element orthogonal to $p$, including the adjoined zero
element when $p=1$.
\end{proof}

The first assertion concerns an attained distance. In a diffuse
algebra, distances from $\omega$ can have supremum $\sqrt2$
without any point attaining that value.

\subsection{Recovering a state from its distances}\label{rig:tests}

A single test against a state supported on~$e$ gives a lower bound for~$\psi(e)$. To recover the
whole probability, split~$e$ into corners on which~$\psi$ is nearly a scalar multiple of the
reference functional. The two functionals need not commute.

\begin{theorem}[Projection tests]\label{rig:testing}
Let~$M$ be any von Neumann algebra, let~$\psi$ be a normal state on~$M$, let~$e$ be a nonzero
projection, and let~$\lambda$ be a faithful normal positive functional on~$eMe$. For~$x\in M$
write~$\lambda_r(x)=\lambda(rxr)/\lambda(r)$ for~$0\ne r\le e$. Then
\begin{equation}\label{rig:test-formula}
 \psi(e)=\sup_{e=\sum_i r_i}\ \sum_i F(\psi,\lambda_{r_i})^2,
\end{equation}
where the supremum runs over finite orthogonal decompositions into nonzero projections. In
particular, if~$M$ admits a faithful normal state~$\omega$, distances to~$\LL(M,\omega)$ determine
every normal state of~$M$.
\end{theorem}

\begin{proof}
Measuring~$r$ and~$1-r$ (omitting zero) gives~$F(\psi,\lambda_r)^2\le\psi(r)$. For a bound in the
other direction, suppose that~$\psi\le b\lambda$ on~$rMr$, with~$b>0$. For every positive
invertible~$x\in M$, Cauchy--Schwarz for~$\psi$ gives
\begin{equation*}
 \psi(r)^2\le\psi(x)\psi(rx^{-1}r)
 \le b\lambda(r)\,\psi(x)\lambda_r(x^{-1}).
\end{equation*}
The arithmetic--geometric mean inequality and~\eqref{pre:variational} imply
\begin{equation}\label{rig:local-loss}
 0\le\psi(r)-F(\psi,\lambda_r)^2
 \le\psi(r)-\frac{\psi(r)^2}{b\lambda(r)}
 \le b\lambda(r)-\psi(r).
\end{equation}
Only the compression of~$x^{-1}$ enters the comparison of the functionals.

Fix~$\delta>0$ and set~$s_0=e$. In the corner with unit~$s_{j-1}$, let~$s_j$ be the support of the
positive part of~$(\psi-j\delta\lambda)|_{s_{j-1}Ms_{j-1}}$ and put~$r_j=s_{j-1}-s_j$. Once~$s_j=0$,
all subsequent terms are zero. The positive and negative parts of a normal hermitian functional have
orthogonal supports. Thus~$\psi\ge j\delta\lambda$ on~$s_jMs_j$, and on each nonzero discarded
corner we have
\begin{equation*}
 (j-1)\delta\lambda\le\psi\le j\delta\lambda
 \qquad\text{on }r_jMr_j .
\end{equation*}
The lower inequality is inherited from the preceding step. The residual projections decrease to
zero, since~$j\delta\lambda(s_j)\le\psi(s_j)\le1$ and~$\lambda$ is faithful and normal. In
particular~$\psi(s_j)\to0$.

Use~$r_1,\ldots,r_n,s_n$ as a partition of~$e$, omitting zero terms. By~\eqref{rig:local-loss} its
total loss is at most~$\delta\lambda(e)+\psi(s_n)$. First let~$n\to\infty$ and
then~$\delta\downarrow0$. This proves~\eqref{rig:test-formula}. Taking~$\lambda=\omega|_{eMe}$
gives~$\psi(e)$ for every~$e$, and spectral approximation determines~$\psi$ on~$M$.
\end{proof}

For~$\psi=\omega_p$, formula~\eqref{rig:test-formula} recovers the generally asymmetric
number~$\omega_p(e)$ from symmetric distances. This is the transition quantity~$P_0$ of Leung, Ng
and Wong~\cite[Eq.~(1.7)]{LNW}, evaluated at~$(\omega_p,\omega_e)$. A single term need not suffice.
In~$M_d(\C)$ with~$d\ge2$ and normalized trace, if~$p$ has rank one and~$e=1$,
then~$F(\varphi_p,\tau)^2$ is the reciprocal of the matrix size. The partition by~$p$ and~$1-p$
gives one.

\subsection{Jordan rigidity}

We adapt the linear extension argument for transition probabilities from~\cite[Theorem~3.2(b)]{LNW}.
Here the testing states suffice because they determine the norm of every self-adjoint element.

\begin{lemma}[Extension from projection tests]\label{rig:norming}
Let~$T:\PP(M)\to\PP(N)$ be an order isomorphism preserving orthogonality in both directions. Suppose
that families of states~$(\psi_i)$ and~$(\chi_i)$ satisfy~$\chi_i(T(e))=\psi_i(e)$ for
all~$e\in\PP(M)$ and
\begin{equation*}
 \|x\|=\sup_i|\psi_i(x)|,\qquad \|y\|=\sup_i|\chi_i(y)|
 \qquad(x\in M_{\rm sa},\ y\in N_{\rm sa}).
\end{equation*}
Then~$T$ extends uniquely to a normal Jordan~$^*$-isomorphism~$J:M\to N$, with~$\chi_i\circ J=\psi_i$.
\end{lemma}

\begin{proof}
For real coefficients~$a_j$ and arbitrary projections~$e_j$,
\begin{equation*}
 \Big\|\sum_j a_jT(e_j)\Big\|
 =\sup_i\Big|\sum_j a_j\psi_i(e_j)\Big|
 =\Big\|\sum_j a_je_j\Big\|.
\end{equation*}
Thus linear extension on the real span is well defined and isometric. Spectral step functions are
norm dense in the self-adjoint part on either side, so the extension is onto. On orthogonal step
functions it preserves squares, hence by continuity it preserves all self-adjoint squares.
Polarization and complexification give a Jordan~$^*$-isomorphism. Its inverse is positive as well,
so it preserves suprema of bounded increasing nets of self-adjoint elements and is normal. The state
identities and uniqueness follow by density.
\end{proof}

If a family contains a state supported under each nonzero projection, it is norming on the
self-adjoint part. Indeed, for~$x=x^*\ne0$ and~$0<\varepsilon<\|x\|$, one of~$x,-x$ has a nonzero
spectral projection above~$\|x\|-\varepsilon$. A state supported there gives the required lower
bound.

\begin{lemma}
\label{rig:jordan-fidelity}
Let $J:M\to N$ be a normal Jordan $^*$-isomorphism. For normal
states $\alpha,\beta$ on $N$,
\begin{equation*}
F(\alpha\circ J,\beta\circ J)=F(\alpha,\beta).
\end{equation*}
If $\omega=\nu\circ J$ for faithful normal states~$\omega,\nu$, then
\begin{equation}
\label{rig:eq-conditioned-intertwining}
\nu_{J(p)}\circ J=\omega_p
\end{equation}
for every nonzero projection $p\in M$.
\end{lemma}

\begin{proof}
A unital Jordan $^*$-isomorphism preserves positivity and
continuous functional calculus for self-adjoint elements. In
particular, it maps $M_+^{\times}$ bijectively onto $N_+^{\times}$, and
\begin{equation*}
J(a^{-1})=J(a)^{-1}\qquad(a\in M_+^{\times}).
\end{equation*}
Substitution in~\eqref{pre:variational} proves the fidelity identity.

Jordan $^*$-isomorphisms also satisfy the quadratic identity
\begin{equation*}
J(pxp)=J(p)J(x)J(p).
\end{equation*}
Consequently,
\begin{equation*}
\nu_{J(p)}(J(x))
  =\frac{\nu(J(pxp))}{\nu(J(p))}
  =\frac{\omega(pxp)}{\omega(p)}
  =\omega_p(x),
\end{equation*}
which proves~\eqref{rig:eq-conditioned-intertwining}.
\end{proof}

\begin{theorem}[Rigidity for faithful normal states]\label{rig:state-rigidity}
Let~$\omega$ and~$\nu$ be faithful normal states on von Neumann algebras~$M$ and~$N$. A
bijection~$\Phi:\LL(M,\omega)\to\LL(N,\nu)$ is a Bures isometry if and only if there is a normal
Jordan~$^*$-isomorphism~$J:M\to N$ such that
\begin{equation*}
 \nu\circ J=\omega,\qquad
 \Phi(\omega_p)=\nu_{J(p)}\quad(0\ne p\in\PP(M)).
\end{equation*}
The map~$J$ is unique.
\end{theorem}

\begin{proof}
By Proposition~\ref{rig:metric-reconstruction}, an isometry as in the statement takes~$\omega$
to~$\nu$. Writing~$\Phi(\omega_p)=\nu_{T(p)}$ and setting~$T(0)=0$ gives an order isomorphism of the
projection lattices preserving orthogonality in both directions. Thus~$T$ takes the finite
orthogonal decompositions of~$e$ bijectively onto those of~$T(e)$. By Theorem~\ref{rig:testing},
\begin{equation*}
 \omega_p(e)
 =\sup_{e=\sum_i r_i}\sum_i F(\omega_p,\omega_{r_i})^2
 =\nu_{T(p)}(T(e))
\end{equation*}
for~$e\ne0$, and the equality of the two evaluations also holds at zero. The two families are
norming by their supports. Lemma~\ref{rig:norming} now gives~$J$, and the identity for~$p=1$
gives~$\nu\circ J=\omega$. Conversely, Lemma~\ref{rig:jordan-fidelity} shows that~$J$ induces the
asserted isometry.
\end{proof}

\begin{example}[The qubit factor]\label{rig:qubit-rigidity}
Write~$\Tr$ for the ordinary matrix trace on~$M_2(\C)$. For the Pauli
matrices~$\sigma_1,\sigma_2,\sigma_3$ and~$u\in S^2$, put~$p(u)=(1+u\cdot\sigma)/2$. Orthogonality
alone records the antipodal map. Conditioning on~$p(u)$ gives the pure state~$x\mapsto\Tr(p(u)x)$
for every faithful reference state, since the corner is one-dimensional. In this case the only
partition of a rank-one projection is trivial, and~\eqref{rig:test-formula} reads
\begin{equation}\label{rig:eq-qubit-fidelity}
 F(\omega_{p(u)},\omega_{p(v)})^2
 =\Tr(p(u)p(v))=\frac{1+u\cdot v}{2}.
\end{equation}
The three coordinate axes therefore determine the image of every point by its inner products with
their images. This is the extra information that rules out nonlinear antipode-preserving
permutations of the sphere.
\end{example}

\subsection{Semifinite traces}

For a semifinite trace, the identity may have infinite trace and hence may not define a normalized
projection state. Finite-trace projections nevertheless determine the full projection lattice
through orthogonality. Trace ratios on nested projections then determine the trace up to a single
global positive factor.

Let $(M,\tau)$ be a nonzero semifinite von Neumann algebra with
faithful normal semifinite trace. Put
\begin{equation*}
V_\tau(M)
 =\{p\in\PP(M):0<\tau(p)<\infty\}.
\end{equation*}
For $p\in V_\tau(M)$, the functional
\begin{equation*}
\varphi_p^\tau(x)=\frac{\tau(pxp)}{\tau(p)}
\end{equation*}
is a normal state with support $p$. Its density in
$L^1(M,\tau)$ is $p/\tau(p)$, so
\begin{equation}
\label{rig:eq-semifinite-fidelity}
F(\varphi_p^\tau,\varphi_q^\tau)
   =\frac{\tau(|pq|)}{\sqrt{\tau(p)\tau(q)}}.
\end{equation}
Here $pq\in L^1(M,\tau)$, since $p,q\in L^2(M,\tau)$.
Denote the resulting state family by
\begin{equation*}
\LL_{\mathrm f}(M,\tau)
   =\{\varphi_p^\tau:p\in V_\tau(M)\}.
\end{equation*}

\begin{lemma}
\label{rig:finite-projection-density}
Every projection $e\in M$ is the supremum of its finite-trace subprojections, so
\begin{equation}
\label{rig:eq-finite-join-density}
e=\bigvee\{p\in V_\tau(M):p\leq e\}.
\end{equation}
The finite-trace projections below $e$, together with zero, are
directed by their joins. In particular, the join of two
finite-trace projections has finite trace.
\end{lemma}

\begin{proof}
If $r\neq0$ is a projection, faithfulness and semifiniteness give
a nonzero element $x$ with $0\leq x\leq r$ and
$\tau(x)<\infty$. For a suitable $\varepsilon>0$, the spectral
projection $f=1_{[\varepsilon,\infty)}(x)$ is nonzero and satisfies
\begin{equation*}
f\leq r,\qquad
\tau(f)\leq\varepsilon^{-1}\tau(x)<\infty.
\end{equation*}
If the supremum on the right of~\eqref{rig:eq-finite-join-density} were strictly smaller than $e$,
the complementary part inside $e$ would contain such an $f$,
which is impossible.

For projections $p,q$, the polar decomposition of
$(1-p)q$ identifies $q-(p\wedge q)$ and
$(p\vee q)-p$ as Murray--von Neumann equivalent projections.
When $p,q$ have finite trace, it follows that
\begin{equation*}
\tau(p\vee q)
   =\tau(p)+\tau(q)-\tau(p\wedge q)
   \leq\tau(p)+\tau(q)<\infty.
\end{equation*}
This also proves directedness.
\end{proof}

\begin{lemma}
\label{rig:orthogonality-completion}
For $e\in\PP(M)$, set
\begin{equation*}
L_\tau(e)=\{p\in V_\tau(M):p\leq e\}.
\end{equation*}
For a subset $S\subseteq V_\tau(M)$, define its orthogonal set by
\begin{equation*}
S^\perp
 =\{p\in V_\tau(M):pq=0\text{ for every }q\in S\}.
\end{equation*}
Then
\begin{equation}
\label{rig:eq-closed-finite-projections}
S^{\perp\perp}
   =L_\tau\left(\bigvee_{p\in S}p\right).
\end{equation}
Consequently, $e\mapsto L_\tau(e)$ identifies
$\PP(M)$ with the subsets $C\subseteq V_\tau(M)$
satisfying $C=C^{\perp\perp}$. Under this identification,
inclusion is the projection order and $C\mapsto C^\perp$ is
orthocomplementation.

Let $(N,\sigma)$ be another von Neumann algebra with faithful
normal semifinite trace. If
\begin{equation*}
T:V_\tau(M)\longrightarrow V_\sigma(N)
\end{equation*}
is a bijection preserving orthogonality in both directions, it
extends uniquely to a complete orthocomplemented lattice
isomorphism
$\widehat T:\PP(M)\to\PP(N)$, determined by
\begin{equation}
\label{rig:eq-extension}
L_\sigma(\widehat T(e))=T[L_\tau(e)],
\qquad
\widehat T(e)=\bigvee_{\substack{p\in V_\tau(M)\\p\leq e}}T(p).
\end{equation}
\end{lemma}

\begin{proof}
Let $a=\bigvee_{p\in S}p$. Orthogonality to every member of $S$
is equivalent to orthogonality to $a$, and hence
\begin{equation*}
S^\perp=L_\tau(1-a).
\end{equation*}
By Lemma~\ref{rig:finite-projection-density}, the supremum of
$L_\tau(1-a)$ is $1-a$. Taking orthogonal sets once more
proves~\eqref{rig:eq-closed-finite-projections}.

It follows that every set fixed by double orthogonality has the
form $L_\tau(e)$. Equation~\eqref{rig:eq-finite-join-density}
shows that this representation is unique and that
\begin{equation*}
e\leq f\quad\Longleftrightarrow\quad
L_\tau(e)\subseteq L_\tau(f).
\end{equation*}
The identity
$L_\tau(e)^\perp=L_\tau(1-e)$ gives orthocomplementation.
Intersections give meets of closed sets, and double orthogonal
closure of unions gives their joins.

Since $T$ is a bijection preserving orthogonality,
\begin{equation*}
T[S^\perp]=T[S]^\perp
\end{equation*}
for every $S\subseteq V_\tau(M)$. It therefore induces a
bijection of the double-orthogonality closed subsets, preserving
their order and orthocomplementation. This defines
$\widehat T$ and proves~\eqref{rig:eq-extension}. For
$p\in V_\tau(M)$,
\begin{equation*}
L_\tau(p)=\{p\}^{\perp\perp},
\end{equation*}
so $\widehat T(p)=T(p)$. Finally, any complete lattice extension
must satisfy the join formula in~\eqref{rig:eq-extension}, proving
uniqueness.
\end{proof}

\begin{theorem}
\label{rig:semifinite-rigidity}
Let $M,N$ be nonzero von Neumann algebras, and let
$\tau,\sigma$ be faithful normal semifinite traces on $M,N$.
A bijection
\begin{equation*}
\Phi:\LL_{\mathrm f}(M,\tau)
   \longrightarrow\LL_{\mathrm f}(N,\sigma)
\end{equation*}
is a Bures isometry if and only if there are a normal Jordan
$^*$-isomorphism $J:M\to N$ and a constant $c>0$ such that
\begin{equation}
\label{rig:eq-global-trace-scale}
\sigma(J(x))=c\,\tau(x)\qquad(x\in M_+)
\end{equation}
as an equality of extended positive values, and
\begin{equation*}
\Phi(\varphi_p^\tau)=\varphi_{J(p)}^\sigma
\qquad(p\in V_\tau(M)).
\end{equation*}
Both $J$ and $c$ are unique.
\end{theorem}

\begin{proof}
Suppose that $\Phi$ is a surjective isometry. Supports give a
bijection $T:V_\tau(M)\to V_\sigma(N)$. By~\eqref{rig:eq-semifinite-fidelity}, or
by~\eqref{pre:zero}, it preserves orthogonality in
both directions. Lemma~\ref{rig:orthogonality-completion} extends
it to a complete orthocomplemented lattice isomorphism
$\widehat T:\PP(M)\to\PP(N)$.

Fix~$p,e\in V_\tau(M)$. Apply Theorem~\ref{rig:testing} with~$\lambda=\tau|_{eMe}$
and~$\psi=\varphi_p^\tau$. Each testing state is~$\varphi_r^\tau$ for a finite-trace
subprojection~$r\le e$, and~$T$ carries the partitions of~$e$ onto those of~$T(e)$. Thus
\begin{equation*}
 \varphi_p^\tau(e)=\varphi_{T(p)}^\sigma(\widehat T(e)).
\end{equation*}
This identity extends to arbitrary~$e$ by~\eqref{rig:eq-extension}, directedness and normality. Both
state families are norming because every nonzero projection contains a nonzero finite-trace
projection. Lemma~\ref{rig:norming} yields a unique normal Jordan~$^*$-isomorphism~$J$
extending~$\widehat T$.

For finite-trace projections $0<p\leq r$, formula~\eqref{rig:eq-semifinite-fidelity} gives
\begin{equation*}
F(\varphi_p^\tau,\varphi_r^\tau)^2
    =\frac{\tau(p)}{\tau(r)}.
\end{equation*}
The corresponding formula for $J(p)\leq J(r)$, together with
the isometry assumption, implies
\begin{equation*}
\frac{\sigma(J(p))}{\tau(p)}
   =\frac{\sigma(J(r))}{\tau(r)}.
\end{equation*}
If $p,q\in V_\tau(M)$, their join $r=p\vee q$ has finite
trace by Lemma~\ref{rig:finite-projection-density}. Applying the
preceding equality to both $p\leq r$ and $q\leq r$ shows that
\begin{equation*}
\frac{\sigma(J(p))}{\tau(p)}
   =\frac{\sigma(J(q))}{\tau(q)}.
\end{equation*}
There is therefore a single constant $c>0$ with
$\sigma(J(p))=c\tau(p)$ on all of $V_\tau(M)$.

For an arbitrary projection $e$, the directed finite-trace
subprojections in~\eqref{rig:eq-finite-join-density}, normality of
$J$, and normality of the traces give
\begin{equation*}
\sigma(J(e))
 =\sup_{\substack{p\leq e\\\tau(p)<\infty}}\sigma(J(p))
 =c\sup_{\substack{p\leq e\\\tau(p)<\infty}}\tau(p)
 =c\tau(e).
\end{equation*}
Zero is allowed in these suprema. Increasing spectral step
approximations of a bounded positive element extend the equality
from projections to every $x\in M_+$, proving~\eqref{rig:eq-global-trace-scale}.

Conversely, let $J,c$ satisfy~\eqref{rig:eq-global-trace-scale}. This equality and its inverse
show that $J$ maps $V_\tau(M)$ bijectively onto
$V_\sigma(N)$. For $x\geq0$, preservation of the quadratic
product gives
\begin{equation*}
\varphi_{J(p)}^\sigma(J(x))
 =\frac{\sigma(J(pxp))}{\sigma(J(p))}
 =\frac{\tau(pxp)}{\tau(p)}
 =\varphi_p^\tau(x).
\end{equation*}
The identity extends to all of~$M$ because its positive cone spans~$M$.
Lemma~\ref{rig:jordan-fidelity} proves that the resulting bijection
is a Bures isometry.

The projection map uniquely determines $J$. For any fixed
$p\in V_\tau(M)$, the identity
\begin{equation*}
c=\frac{\sigma(J(p))}{\tau(p)}
\end{equation*}
then proves uniqueness of the scale.
\end{proof}

\begin{remark}
\label{rig:scale-remark}
Multiplying a semifinite trace by a positive scalar leaves every normalized projection state
unchanged. Theorem~\ref{rig:semifinite-rigidity} shows that this is the only freedom in the trace. A
finite-trace join compares any two finite-trace projections, so the scale is global even when the
center is nontrivial. When
$\tau(1)=\sigma(1)=1$, equation~\eqref{rig:eq-global-trace-scale} forces $c=1$.
\end{remark}

\begin{corollary}[Extension to normal states]\label{rig:extension}
In both Theorems~\ref{rig:state-rigidity} and~\ref{rig:semifinite-rigidity}, the isometry has a
unique isometric extension to the full normal state spaces. It is given by~$\psi\mapsto\psi\circ
J^{-1}$.
\end{corollary}

\begin{proof}
Existence follows from Lemma~\ref{rig:jordan-fidelity} and the intertwining identities. Any
extension fixes the distances from the image of~$\psi$ to the target family. By
Theorem~\ref{rig:testing} these determine its values on projections, first on finite-trace
projections in the semifinite case and then on all projections by normality.
\end{proof}

\section{The centralizer and traciality}\label{trc:section}

Let~$\omega$ be a faithful normal state on~$M$. For~$0\ne q\le p$, the squared fidelity
of~$\omega_p$ and~$\omega_q$ is the ratio~$\omega(q)/\omega(p)$. For a fixed nonzero~$p$, this ratio
bounds the squared fidelity from above for every nonzero~$q$ precisely when~$p$ belongs to the
centralizer of~$\omega$.

\subsection{Nested projections}

\begin{proposition}
\label{trc:nested}
If $0\neq q\leq p$, then
\begin{equation}
\label{trc:eq-nested}
F(\omega_p,\omega_q)
  =\sqrt{\frac{\omega(q)}{\omega(p)}}.
\end{equation}
If $\omega$ is tracial, the equality in~\eqref{trc:eq-nested} also implies $q\leq p$.
\end{proposition}

\begin{proof}
The state $\omega_p$ assigns probability
$\omega_p(q)=\omega(q)/\omega(p)$ to $q$. Since $pq=qp=q$,
its conditioning by $q$ satisfies
\begin{equation*}
(\omega_p)_q(x)
 =\frac{\omega(pq xq p)/\omega(p)}
        {\omega(q)/\omega(p)}
 =\omega_q(x).
\end{equation*}
Apply Lemma~\ref{rig:conditioning} to the normal state
$\omega_p$ and the projection $q$.

If $\omega$ is tracial, equality in~\eqref{trc:eq-nested} means
$\omega(|pq|)=\omega(q)$. Since $0\leq|pq|\leq q$,
faithfulness gives $|pq|=q$, hence $qpq=q$ and $q\leq p$.
\end{proof}

\subsection{A metric test for the centralizer}

For~$p\in\PP(M)$, membership in the centralizer
\begin{equation*}
 M_\omega=\{a\in M:\omega(ax)=\omega(xa)\text{ for all }x\in M\}
\end{equation*}
means that deleting the two off-diagonal corners relative to~$p$ leaves~$\omega$ unchanged. Indeed
the difference is the functional
\begin{equation*}
 f_p(x)=\omega(x)-\omega(pxp)-\omega((1-p)x(1-p)),
\end{equation*}
and~$f_p((2p-1)x)=\omega(px-xp)$. The next criterion uses only pairwise fidelities and radial probabilities.

\begin{theorem}[Centralizer criterion]\label{trc:trace-characterization}
Fix a nonzero projection~$p$ and a faithful normal state~$\omega$. The following conditions are equivalent.
\begin{enumerate}
\item $p\in M_\omega$.
\item For every nonzero projection~$q$,
\begin{equation}\label{trc:eq-global-bound}
 F(\omega_p,\omega_q)\le\sqrt{\frac{\omega(q)}{\omega(p)}}.
\end{equation}
\item For each~$x=x^*\in M$, there exists~$\varepsilon>0$ such that, with~$p_t=e^{itx}pe^{-itx}$,
\begin{equation}\label{trc:eq-local-bound}
 F(\omega_p,\omega_{p_t})\le\sqrt{\frac{\omega(p_t)}{\omega(p)}}
 \qquad (|t|<\varepsilon).
\end{equation}
\end{enumerate}
If~$p\in M_\omega$, equality in~\eqref{trc:eq-global-bound} holds precisely for~$q\le p$.
\end{theorem}

\begin{proof}
If~$p\in M_\omega$, measurement of~$q$ gives
\begin{equation*}
 \omega(p)F(\omega_p,\omega_q)^2
 \le\omega(pqp)
 =\omega(q)-\omega((1-p)q(1-p))\le\omega(q).
\end{equation*}
Equality forces~$q(1-p)=0$ by faithfulness. The converse follows from Proposition~\ref{trc:nested}.
This proves~\textup{(i)}$\Rightarrow$\textup{(ii)}, and restriction to the indicated orbits
gives~\textup{(iii)}.

Assume~\textup{(iii)} and choose a unit vector~$\xi$ implementing~$\omega$.
Write~$r(t)=\omega(p_t)$. The implementing vectors~$\eta_t=p_t\xi/\sqrt{r(t)}$ vary differentiably
near zero since~$p_t$ is norm differentiable and~$r(0)>0$. Hence
\begin{equation*}
 \sqrt{r(t)/r(0)}\ \ge F(\omega_p,\omega_{p_t})
 \ge 1-\tfrac12\|\eta_t-\eta_0\|^2\ge1-Ct^2
\end{equation*}
for small~$|t|$. The left side is differentiable and equals one at zero. Considering both signs
of~$t$ gives~$0=r'(0)=i\omega(xp-px)$. Since~$x$ was arbitrary, complex linearity gives~$p\in
M_\omega$.
\end{proof}

\begin{corollary}\label{trc:metric-traciality}
The unpointed metric determines the projections in the centralizer. The reference state is tracial
if and only if~\eqref{trc:eq-global-bound} holds for every ordered pair of nonzero projections.
\end{corollary}

\begin{proof}
Both sides of~\eqref{trc:eq-global-bound} are metric quantities by~\eqref{rig:eq-state-values}. The
centralizer contains all projections precisely when it contains their closed linear span~$M$.
\end{proof}

The same metric also measures the failure of a projection to belong to the centralizer. For~$0<p<1$,
\begin{equation*}
 \|\omega(p\,\cdot)-\omega(\,\cdot\,p)\|
 =2\sup_{q\in\PP(M)}
 |\omega(q)-\omega(p)\omega_p(q)-\omega(1-p)\omega_{1-p}(q)|.
\end{equation*}
Indeed, left multiplication by~$2p-1$ is isometric, so the left side is~$\|f_p\|$. The positive and
negative parts of~$f_p$ have equal mass because~$f_p(1)=0$. Evaluating on their support projections
gives the formula. All the terms on the right are recovered by Theorem~\ref{rig:testing}.

\subsection{Equality without inclusion}

\begin{example}
\label{trc:qubit-counterexample}
Let $M=M_2(\C)$, let $\Tr$ be the ordinary
matrix trace, and set
\begin{equation*}
\rho=
\begin{pmatrix}
\tfrac12&\tfrac14\\[2pt]
\tfrac14&\tfrac12
\end{pmatrix},
\qquad
\omega(a)=\Tr(\rho a).
\end{equation*}
The eigenvalues of $\rho$ are $3/4$ and $1/4$, so
$\omega$ is faithful. Let
\begin{equation*}
p=|e_1\rangle\langle e_1|,
\qquad
v_t=\cos t\,e_1-\sin t\,e_2,
\qquad
q_t=|v_t\rangle\langle v_t|.
\end{equation*}
Conditioning a faithful state on a rank-one projection produces
the corresponding pure state. Consequently, for
$0\leq t\leq\pi/4$,
\begin{equation*}
F(\omega_p,\omega_{q_t})=\cos t,
\qquad
\omega(p)=\frac12,
\qquad
\omega(q_t)=\frac12-\frac14\sin(2t).
\end{equation*}
For $0<t<\pi/4$,
\begin{equation*}
F(\omega_p,\omega_{q_t})^2
   -\frac{\omega(q_t)}{\omega(p)}
 =\sin t\,(\cos t-\sin t)>0,
\end{equation*}
so the tracial upper bound fails along this unitary orbit.

At $t=\pi/4$, write
\begin{equation*}
q=q_{\pi/4}
 =\frac12
\begin{pmatrix}
1&-1\\
-1&1
\end{pmatrix}.
\end{equation*}
Then
\begin{equation*}
\omega(q)=\frac14,\qquad
F(\omega_p,\omega_q)=\frac1{\sqrt2}
   =\sqrt{\frac{\omega(q)}{\omega(p)}}.
\end{equation*}
Nevertheless, $p$ and $q$ are distinct rank-one projections,
so $q\not\leq p$. The order reconstruction~\eqref{rig:eq-order-from-orthogonality} applies to this example
without change.
\end{example}

\section{Optimal finite projective measurements}\label{meas:section}

Throughout this section, $(M,\tau)$ is a finite von Neumann algebra with a faithful normal tracial
state. For nonzero projections $p,q\in M$, put
\begin{equation*}
\alpha=\tau(p),\qquad \beta=\tau(q),\qquad
\varphi_p(a)=\frac{\tau(pa)}{\alpha},\qquad
\varphi_q(a)=\frac{\tau(qa)}{\beta}.
\end{equation*}
For a finite projective measurement $\EE=\{e_1,\ldots,e_m\}$, abbreviate its classical overlap as
\begin{equation*}
\BC_{\EE}(p,q)
 =\sum_{i=1}^m\sqrt{\varphi_p(e_i)\varphi_q(e_i)}.
\end{equation*}
Two decompositions of the pair will be useful. The principal angles describe the available
two-dimensional measurements, while the polar decomposition of~$pq$ detects equality for an
arbitrary measurement in~$M$.

\subsection{The angle operator}\label{meas:angles}

The same coordinates will be used for measurements, commuting approximation and length.
Write~$N=W^*(p,q)$ and
\begin{equation}\label{meas:angles-central}
 C=|p+q-1|,\qquad S=|p-q|.
\end{equation}
Expanding the squares shows that~$C^2+S^2=1$ and that both squares commute with~$p,q$. Thus~$C,S\in
Z(N)$. Write~$e_{11}=p\wedge q$, $e_{10}=p\wedge q^\perp$, $e_{01}=p^\perp\wedge q$
and~$e_{00}=p^\perp\wedge q^\perp$. They are central in~$N$. On their sum the projections commute.
On the remaining central projection~$g=1-\sum e_{ij}$ the two-projection
representation~\cite{Halmos1969} is
\begin{equation}\label{ctx:Halmos-form}
 p=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 q=\begin{pmatrix}C^2&CS\\CS&S^2\end{pmatrix}.
\end{equation}
In this display the entries~$C,S$ denote the common diagonal coordinates of the central operators.
To see why the representation is internal to~$N$, put~$a=pqp$ and~$b=(1-p)qp$ on~$g$.
Then~$b^*b=a-a^2$, and~$a$ has neither zero nor one as an eigenvalue in the~$p$-corner. The same
argument on the opposite corner gives full final support for~$b$. Its polar part identifies the
corners, making~$b$ the positive off-diagonal entry~$\sqrt{a(1-a)}$. The off-diagonal equation
in~$q^2=q$ forces the other diagonal entry to be~$1-a$, since~$\sqrt{a(1-a)}$ has dense range. This
proves~\eqref{ctx:Halmos-form}, and the matrix units and~$C$ generate~$gN$.

We use the ordinary two-dimensional trace~$\Tr$ in these coordinates. If~$\nu$ is half the spectral
measure of~$C$ on~$g$ for~$\tau$, then
\begin{equation}\label{meas:fibres}
 \tau(gy)=\int_{(0,1)}\Tr(y(c))\,d\nu(c)\quad(y\in N),\qquad
 \nu((0,1))=\tfrac12\tau(g)\le\min(\alpha,\beta).
\end{equation}
Indeed, the diagonal corners have equal trace on every central cut, and the off-diagonal entries
have trace zero. Here~$c$ is the cosine of the principal angle, and~$|pq|=Cq$ on~$g$. The
construction also applies to finite-trace pairs in a semifinite algebra, by working in~$(p\vee
q)M(p\vee q)$ and retaining the original trace.

\subsection{Equality in the measurement bound}

Substituting the density square roots~$p/\sqrt\alpha$ and~$q/\sqrt\beta$
in~\eqref{pre:tracial-fidelity} gives
\begin{equation}\label{meas:projection-fidelity}
 \sqrt{\alpha\beta}\,F(\varphi_p,\varphi_q)
 =\tau(|pq|)=\tau(e_{11})+\int_{(0,1)} c\,d\nu(c).
\end{equation}
To characterize the measurements that attain this value we need the polar part of~$pq$ in~$M$. For
finite-dimensional classifications of optimal measurements for singular states
see~\cite{ChenZhu2025}.

\begin{theorem}[Equality criterion]\label{meas:equality}
Write
\begin{equation*}
pq=v|pq|,\qquad
r=vv^*=s(pqp),\qquad
p_0=p-r=p\wedge q^\perp.
\end{equation*}
For a finite projective measurement $\EE=\{e_i\}_{i=1}^m$, set
\begin{equation*}
a_i=\tau(pe_i),\qquad b_i=\tau(qe_i),\qquad
e_0=\sum_{b_i=0}e_i,\qquad
K=\sum_{b_i>0}\sqrt{\frac{a_i}{b_i}}\,e_i.
\end{equation*}
Then
\begin{equation*}
F(\varphi_p,\varphi_q)\le \BC_{\EE}(p,q).
\end{equation*}
\Needspace{3\baselineskip}
The following conditions are equivalent.
\begin{enumerate}
\item $\BC_{\EE}(p,q)=F(\varphi_p,\varphi_q)$,
\item for every $i$ with $b_i>0$,
\begin{equation*}
e_i p_0=0,\qquad
e_i v=\sqrt{\frac{a_i}{b_i}}\,e_iq,
\end{equation*}
\item
\begin{equation*}
p_0\le e_0,\qquad (1-e_0)v=Kq.
\end{equation*}
\end{enumerate}
Moreover, $e_0\le q^\perp$, $K\ge0$, $Ke_0=0$, and $K$ has finite spectrum.
\end{theorem}

\begin{proof}
Since $v^*p=v^*$, the polar decomposition gives
$v^*q=v^*pq=|pq|$. Therefore
\begin{equation*}
\begin{aligned}
\tau(|pq|)
 &=\sum_i\operatorname{Re}\tau(v^*e_iq)\\
 &\le\sum_i|\tau(v^*e_iq)|\\
 &\le\sum_i
       \|e_iv\|_2\,\|e_iq\|_2\\
 &=\sum_i\sqrt{\tau(re_i)b_i}\\
 &\le\sum_i\sqrt{a_i b_i}.
\end{aligned}
\end{equation*}
Dividing by $\sqrt{\alpha\beta}$ proves the inequality.

Every difference in this chain is a sum of nonnegative terms. For an index with $b_i>0$, equality in
the last inequality is equivalent to
$\tau(p_0e_i)=0$. Since
$\tau(p_0e_i)=\|e_ip_0\|_2^2$, faithfulness gives $e_ip_0=0$.
Equality in the preceding two inequalities then says that the $L^2(M,\tau)$ vectors $e_iv$ and
$e_iq$ are proportional by a nonnegative scalar. Their norms determine the proportionality constant
as
$\sqrt{a_i/b_i}$. This includes $a_i=0$, when $e_iv=0$.
For $b_i=0$, the vector $e_iq$ vanishes and the corresponding terms are all zero. This proves the
equivalence of the first two conditions.

The equality $b_i=0$ implies $e_iq=0$, so $e_0\le q^\perp$. Summing the identities in the second
condition gives the third condition. Conversely, multiplication of the third condition on the left
by each $e_i$ with $b_i>0$ recovers the second condition. The remaining assertions follow from the
definition of $K$.
\end{proof}

Extending the polar partial isometry to a unitary turns the measurement deficit into a sum of
squared $L^2$ errors.

\begin{proposition}[Measurement deficit]\label{meas:deficit}
Let $U\in M$ be any unitary extending the polar partial isometry of $pq$, so that $pq=U|pq|$. With
the notation of Theorem~\ref{meas:equality},
\begin{equation}\label{meas:eq-deficit}
\begin{aligned}
&\sqrt{\alpha\beta}\,
\bigl(\BC_{\EE}(p,q)-F(\varphi_p,\varphi_q)\bigr)\\
&\qquad=\frac12\sum_{a_i b_i>0}
\sqrt{\frac{b_i}{a_i}}\,
\left\|e_ipU-\sqrt{\frac{a_i}{b_i}}\,e_iq\right\|_2^2.
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
The initial and final projections of $v$ are equivalent. In a finite von Neumann algebra their
complements are equivalent as well, so $v$ extends to a unitary $U$. Set $Z_i=e_ipU$ and $Y_i=e_iq$.
Then
\begin{equation*}
\|Z_i\|_2^2=a_i,\qquad \|Y_i\|_2^2=b_i,\qquad
\sum_i\operatorname{Re}\tau(Z_i^*Y_i)=\tau(|pq|).
\end{equation*}
For $a_i b_i>0$, expansion of the square gives
\begin{equation*}
\frac12\sqrt{\frac{b_i}{a_i}}\,
\left\|Z_i-\sqrt{\frac{a_i}{b_i}}Y_i\right\|_2^2
=\sqrt{a_i b_i}-\operatorname{Re}\tau(Z_i^*Y_i).
\end{equation*}
If $a_i b_i=0$, both terms on the right vanish. Summation proves the identity.
\end{proof}

\begin{corollary}\label{meas:quantitative-equality}
Suppose $L>0$ and $a_i/b_i\le L$ whenever $a_i b_i>0$. Then
\begin{equation*}
\sum_{a_i b_i>0}
\left\|e_ipU-\sqrt{\frac{a_i}{b_i}}\,e_iq\right\|_2^2
\le
2\sqrt{\alpha\beta L}\,
\bigl(\BC_{\EE}(p,q)-F(\varphi_p,\varphi_q)\bigr).
\end{equation*}
\end{corollary}

\begin{proof}
In~\eqref{meas:eq-deficit}, each coefficient $\sqrt{b_i/a_i}$ is at least $L^{-1/2}$.
\end{proof}

\subsection{Support-compatible measurements}

The spectral algebra of $|pq|$, together with $q^\perp$, preserves the fidelity of the pair. In this
algebra, finite exact attainment reduces to a finite-spectrum condition.

\begin{proposition}[Abelian reduction]\label{meas:abelian-reduction}
Let $x=|pq|$ and
\begin{equation*}
A_{p,q}=W^*(x,q^\perp).
\end{equation*}
Then
\begin{equation*}
F(\varphi_p|_{A_{p,q}},\varphi_q|_{A_{p,q}})
=F(\varphi_p,\varphi_q).
\end{equation*}
Moreover,
\begin{equation*}
F(\varphi_p,\varphi_q)
=\inf_{\EE\subseteq\PP(A_{p,q})}
  \BC_{\EE}(p,q)
=\inf_{\EE\subseteq\PP(M)}
  \BC_{\EE}(p,q),
\end{equation*}
where both infima range over finite projective measurements with sum $1$.
\end{proposition}

\begin{proof}
The algebra $qA_{p,q}$ is generated by $x$ with unit $q$, and
$q^\perp A_{p,q}=\C q^\perp$. For $b\in qA_{p,q}$,
\begin{equation*}
\tau(pb)=\tau(qpqb)=\tau(x^2b),\qquad \tau(qb)=\tau(b).
\end{equation*}
Thus the restrictions of the two states to $qA_{p,q}$ have densities $x^2/\alpha$ and $q/\beta$
relative to $\tau$. The restriction of $\varphi_q$ to $q^\perp A_{p,q}$ is zero. The commutative
fidelity formula consequently gives
$\tau(x)/\sqrt{\alpha\beta}$.

To approximate this fidelity by finite measurements, take a finite spectral partition of $x$ in the
corner $qMq$, with nonzero projections $f_j$ summing to $q$, and adjoin $q^\perp$ when it is
nonzero. The resulting measurement satisfies
\begin{equation}\label{meas:eq-spectral-overlap}
\BC_{\EE}(p,q)
 =\frac1{\sqrt{\alpha\beta}}
   \sum_j\sqrt{\tau(x^2f_j)\tau(f_j)}.
\end{equation}
If the spectral intervals have length at most $\delta$, both
$\tau(xf_j)/\tau(f_j)$ and
$\sqrt{\tau(x^2f_j)/\tau(f_j)}$ lie in the same interval. Hence
\begin{equation*}
0\le
\BC_{\EE}(p,q)
-\frac{\tau(x)}{\sqrt{\alpha\beta}}
\le \delta\sqrt{\frac{\beta}{\alpha}}.
\end{equation*}
Letting $\delta$ tend to zero, and applying the lower bound in Theorem~\ref{meas:equality} to
arbitrary projective measurements, proves both infimum identities.
\end{proof}

\begin{definition}\label{meas:q-compatible}
A finite projective measurement $\EE=\{e_i\}$ is \emph{$q$-compatible} if $e_iq=qe_i$ for every $i$.
It \emph{refines $q$} if each $e_i$ is dominated by either $q$ or $q^\perp$.
\end{definition}

\begin{theorem}[Finite exact measurements compatible with a support]\label{meas:compatible}
Let $x=|pq|$. For a $q$-compatible measurement $\EE=\{e_i\}$, write
\begin{equation*}
f_i=e_iq,\qquad g_i=e_iq^\perp.
\end{equation*}
It attains fidelity if and only if, for each $i$ with $f_i\ne0$, there is a scalar $\lambda_i\ge0$ such that
\begin{equation*}
xf_i=\lambda_i f_i,\qquad pg_i=0.
\end{equation*}
Consequently, the following conditions are equivalent.
\begin{enumerate}
\item $x$ has finite spectrum,
\item some finite projective measurement refining $q$ attains fidelity,
\item some finite $q$-compatible projective measurement attains fidelity,
\item some finite projective measurement in $A_{p,q}$ attains fidelity.
\end{enumerate}
\end{theorem}

\begin{proof}
First suppose a measurement refines $q$. For an atom $f_i\le q$, the relation $qv=x$ gives
$f_iv=f_ix$, and $f_ip_0=0$ holds automatically. Theorem~\ref{meas:equality} therefore says that the
measurement attains fidelity exactly when
$f_ix=\lambda_i f_i$ for every such atom. Taking adjoints gives the equivalent relation $xf_i=\lambda_i f_i$.

For a general $q$-compatible measurement, split each $e_i$ into its nonzero parts $f_i$ and $g_i$.
The refined overlap is no larger than the original overlap. For an index with $f_i\ne0$, the
difference between the corresponding unnormalized summands is
\begin{equation*}
\sqrt{\bigl(\tau(pf_i)+\tau(pg_i)\bigr)\tau(f_i)}
-\sqrt{\tau(pf_i)\tau(f_i)}.
\end{equation*}
It vanishes precisely when $\tau(pg_i)=0$, equivalently $pg_i=0$. The characterization follows by
combining this observation with the preceding paragraph and the lower bound by fidelity.

If a finite $q$-compatible measurement attains fidelity, its nonzero $f_i$ sum to $q$ and make $x$
scalar on each summand. Thus $x$ has finite spectrum. Conversely, its finite spectral resolution in
$qMq$, together with $q^\perp$ when nonzero, supplies an attaining measurement in $A_{p,q}$ refining
$q$. Every measurement in $A_{p,q}$ is $q$-compatible, which completes the equivalence.
\end{proof}

\subsection{Exact measurements with continuous spectrum}

\begin{proposition}\label{meas:positive-transport}
Suppose a finite-spectrum positive element $K\in M$ satisfies $p=KqK$. Then the spectral projections
corresponding to all eigenvalues of $K$, including $0$ when present, form a finite projective
measurement attaining fidelity.
\end{proposition}

\begin{proof}
Write $K=\sum_i\lambda_i e_i$, with $\lambda_i\ge0$. Traciality gives
\begin{equation*}
\tau(pe_i)=\lambda_i^2\tau(qe_i).
\end{equation*}
Moreover,
\begin{equation*}
qpq=qKqKq=(qKq)^2,
\end{equation*}
and $qKq\ge0$, so $|pq|=qKq$. It follows that
\begin{equation*}
\sum_i\sqrt{\tau(pe_i)\tau(qe_i)}
=\sum_i\lambda_i\tau(qe_i)
=\tau(Kq)
=\tau(|pq|).\qedhere
\end{equation*}
\end{proof}

\begin{example}[A continuous spectrum with three exact outcomes]\label{meas:continuous-example}
Let
\begin{equation*}
M=L^\infty([0,1])\overline\otimes M_3(\C),
\qquad
\tau(a)=\int_0^1\frac{\Tr(a(t))}{3}\,dt,
\end{equation*}
and define unit vectors
\begin{equation*}
\xi_t=
\begin{pmatrix}
2\sqrt{t/5}\\ \sqrt{1-t}\\ \sqrt{t/5}
\end{pmatrix},
\qquad
\eta_t=
\begin{pmatrix}
\sqrt{t/5}\\ \sqrt{1-t}\\ 2\sqrt{t/5}
\end{pmatrix}.
\end{equation*}
Set $q(t)=\xi_t\xi_t^*$ and $p(t)=\eta_t\eta_t^*$. Then
$\alpha=\beta=1/3$ and
\begin{equation*}
\langle\xi_t,\eta_t\rangle=1-\frac t5,
\qquad
|pq|(t)=\left(1-\frac t5\right)q(t).
\end{equation*}
Thus $|pq|$ has spectrum $\{0\}\cup[4/5,1]$.
Nevertheless, the three constant coordinate projections yield
\begin{equation*}
\bigl(\varphi_p(e_i)\bigr)_{i=1}^3
 =\left(\frac1{10},\frac12,\frac25\right),
\qquad
\bigl(\varphi_q(e_i)\bigr)_{i=1}^3
 =\left(\frac25,\frac12,\frac1{10}\right),
\end{equation*}
and hence
\begin{equation*}
\BC_{\EE}(p,q)=\frac9{10}
 =\int_0^1\left(1-\frac t5\right)dt
 =F(\varphi_p,\varphi_q).
\end{equation*}
This also follows from Proposition~\ref{meas:positive-transport}, since
$p=KqK$ for $K=\operatorname{diag}(1/2,1,2)$.

The construction occurs inside every type $II_1$ factor. Indeed, choose three equivalent orthogonal
projections of trace $1/3$, identify the resulting matrix decomposition, and place a diffuse abelian
algebra in its first diagonal corner.
Theorem~\ref{meas:compatible} rules out any finite attaining measurement compatible with~$q$.
Theorem~\ref{pvm:main} will show that no finite projective measurement in~$W^*(p,q)$ attains
fidelity for this pair.
\end{example}

\subsection{Three positive effects}

A finite positive operator-valued measure (POVM) is a family of positive elements of $M$ summing to
$1$. For projection states, three effects always suffice to attain fidelity. On each generic
two-dimensional block, the construction is the equal-prior unambiguous discrimination measurement
for the two unit vectors. Bergou--Feldman--Hillery study its assembly for equal-dimensional
subspaces~\cite{BergouFeldmanHillery2006}. The two-projection representation~\cite{Halmos1969} gives
the form below for arbitrary ranks and angle spectra.

\begin{proposition}\label{meas:three-effects}
For every pair of nonzero projections $p,q\in M$, there is a POVM
$(E_p,E_q,E_?)$ with at most three nonzero effects such that
\begin{equation*}
\begin{array}{c|ccc}
 & E_p&E_q&E_?\\ \hline
\varphi_p&1-c/\alpha&0&c/\alpha\\
\varphi_q&0&1-c/\beta&c/\beta
\end{array}
\qquad\text{where }c=\tau(|pq|).
\end{equation*}
Its classical overlap is $c/\sqrt{\alpha\beta}=F(\varphi_p,\varphi_q)$.
\end{proposition}

\begin{proof}
On the generic part~\eqref{ctx:Halmos-form} set
\begin{equation*}
E_p=(1+C)^{-1}(1-q),\qquad
E_q=(1+C)^{-1}(1-p),\qquad
E_?=1-E_p-E_q.
\end{equation*}
The first two effects are positive. The third is
\begin{equation*}
E_?=\frac{C}{1+C}
\begin{pmatrix}1+C&S\\S&1-C\end{pmatrix}\ge0,
\end{equation*}
because the displayed matrix is the product of the column
$(\sqrt{1+C},\sqrt{1-C})^{\mathsf T}$ and its adjoint.
Direct multiplication gives
\begin{equation*}
pE_q=0,\quad qE_p=0,\quad
pE_?p=Cp,\quad qE_?q=Cq.
\end{equation*}
The two diagonal corners have the same trace, and $|pq|=Cq$ on this part. Consequently both
$\tau(pE_?)$ and $\tau(qE_?)$ equal its contribution to $\tau(|pq|)$.

Add~$e_{10}$ to~$E_p$, $e_{01}$ to~$E_q$ and~$e_{11}+e_{00}$ to~$E_?$. The resulting three effects
are positive and sum to $1$. Their traces against $p$ and $q$ are respectively
$(\alpha-c,0,c)$ and $(0,\beta-c,c)$, which proves the assertion.
\end{proof}

\begin{remark}\label{meas:povm-scope}
The effects in Proposition~\ref{meas:three-effects} need not be projections, so they need not
generate a Boolean context. An attaining projective measurement satisfies the criterion in
Theorem~\ref{meas:equality}. Theorem~\ref{meas:compatible} gives the criterion for $q$-compatible
measurements.
\end{remark}

\section{Finite spectral approximation}\label{app:section}

Spectral measurements reduce the fidelity deficit to the gap between the root mean square and the
mean on each spectral cell. A sharp interval estimate yields a universal finite-outcome bound, while
scalar quantization describes the optimum for a fixed distribution.

Let $p,q$ be nonzero projections in a finite tracial von Neumann algebra, and put $\alpha=\tau(p)$,
$\beta=\tau(q)$ and $x=|pq|\in qMq$.
The spectral distribution of $x$ with respect to the normalized trace of $qMq$ is the probability measure
\begin{equation*}
\mu(B)=\frac{\tau(1_B^{\,q}(x))}{\beta},
\qquad B\subseteq[0,1]\ \text{Borel},
\end{equation*}
where the superscript indicates spectral calculus in the corner with unit $q$.
For a finite measurable partition $\pi=\{B_1,\ldots,B_m\}$, discard the $\mu$-null cells and take
the spectral projections
$e_i=1_{B_i}^{\,q}(x)$, together with $q^\perp$ when nonzero.
Denote the resulting projective measurement by $\EE_\pi$.

Write $w_i=\mu(B_i)$ and let $\mathbb E_i$ denote conditional expectation with respect to the
normalized restriction of $\mu$ to $B_i$. Formula~\eqref{meas:eq-spectral-overlap} becomes
\begin{equation}\label{app:eq-deficit}
\begin{aligned}
\BC_{\EE_\pi}(p,q)-F(\varphi_p,\varphi_q)
&=\sqrt{\frac{\beta}{\alpha}}\,D_\mu(\pi),\\
D_\mu(\pi)
&=\sum_i w_i\left(\sqrt{\mathbb E_i(t^2)}-\mathbb E_i(t)\right).
\end{aligned}
\end{equation}
The quantity $D_\mu(\pi)$ is nonnegative and depends only on the spectral distribution and the partition.

\subsection{An exact interval bound}

\begin{lemma}\label{app:interval-gap}
Let $0\le l\le u$, and let $X$ be a random variable taking values in $[l,u]$. Then
\begin{equation*}
0\le
\sqrt{\mathbb E(X^2)}-\mathbb E(X)
\le
G(l,u):=\frac{(u-l)^2}{4(u+l)},
\end{equation*}
with $G(0,0)=0$. For $l<u$, the upper bound is attained by a distribution supported on the two
endpoints, with
\begin{equation*}
\mathbb P(X=u)=\frac{u+3l}{4(u+l)},
\qquad
\mathbb P(X=l)=\frac{3u+l}{4(u+l)}.
\end{equation*}
\end{lemma}

\begin{proof}
The lower bound is Cauchy--Schwarz. Since
$(X-l)(X-u)\le0$,
\begin{equation*}
\mathbb E(X^2)\le(l+u)m-lu,\qquad m=\mathbb E(X).
\end{equation*}
Consequently the gap is at most
$\sqrt{(l+u)m-lu}-m$ for $m\in[l,u]$.
If $l<u$, this concave function reaches its maximum where
$\sqrt{(l+u)m-lu}=(l+u)/2$. Substitution gives
$(u-l)^2/[4(u+l)]$. The stated endpoint distribution has precisely this mean and makes the preceding
quadratic inequality an equality. The case $l=u$ is immediate.
\end{proof}

\begin{theorem}[A universal outcome bound]\label{app:outcome-bound}
After interchanging $p$ and $q$ if necessary, suppose $\alpha\ge\beta$.
For every integer $n\ge1$, there is a projective measurement $\EE_n$ in $A_{p,q}$ with at most $n+1$
atoms such that
\begin{equation}\label{app:eq-upper}
0\le
\BC_{\EE_n}(p,q)-F(\varphi_p,\varphi_q)
\le
\frac{\sqrt{\beta/\alpha}}{2n(n+1)}
\le\frac1{2n(n+1)}.
\end{equation}
One may take the spectral intervals with endpoints
\begin{equation}\label{app:eq-grid}
t_j=\frac{j(j+1)}{n(n+1)},\qquad j=0,\ldots,n,
\end{equation}
and adjoin $q^\perp$ when nonzero.
\end{theorem}

\begin{proof}
Choose disjoint intervals with the endpoints in~\eqref{app:eq-grid}. Endpoints common to two
intervals may be assigned to either one. For consecutive endpoints,
\begin{equation*}
t_{j+1}-t_j=\frac{2(j+1)}{n(n+1)},\qquad
t_{j+1}+t_j=\frac{2(j+1)^2}{n(n+1)}.
\end{equation*}
Thus
\begin{equation*}
G(t_j,t_{j+1})=\frac1{2n(n+1)}
\qquad (0\le j<n).
\end{equation*}
Apply Lemma~\ref{app:interval-gap} to the conditional distribution on each nonnull cell. Since the
cell masses sum to $1$,
$D_\mu(\pi)\le1/[2n(n+1)]$. Equation~\eqref{app:eq-deficit} proves the result.
\end{proof}

\begin{corollary}\label{app:hellinger-bound}
For the measurement in Theorem~\ref{app:outcome-bound},
\begin{equation*}
0\le
d_B(\varphi_p,\varphi_q)^2
-d_{H,\EE_n}(\varphi_p,\varphi_q)^2
\le\frac{\sqrt{\beta/\alpha}}{n(n+1)}.
\end{equation*}
In particular,
\begin{equation*}
0\le
d_B(\varphi_p,\varphi_q)
-d_{H,\EE_n}(\varphi_p,\varphi_q)
\le\frac{(\beta/\alpha)^{1/4}}{\sqrt{n(n+1)}}.
\end{equation*}
\end{corollary}

\begin{proof}
The difference of the squared distances is twice the overlap deficit. For $a\ge b\ge0$, $(a-b)^2\le a^2-b^2$.
\end{proof}

The grid in~\eqref{app:eq-grid} minimizes the worst-case deficit when the interval endpoints are
chosen before the spectral distribution.

\begin{proposition}[Optimal fixed interval grids]\label{app:grid-minimax}
For $0=t_0<t_1<\cdots<t_n=1$, let $\pi_{\boldsymbol t}$ be its interval partition, with any fixed
convention at common endpoints. Then
\begin{equation}\label{app:eq-minimax}
\inf_{\boldsymbol t}\
\sup_{\mu\in\PP([0,1])}
D_\mu(\pi_{\boldsymbol t})
=\frac1{2n(n+1)}.
\end{equation}
Here $\PP([0,1])$ denotes the Borel probability measures on $[0,1]$.
The unique minimizing set of endpoints is~\eqref{app:eq-grid}.
\end{proposition}

\begin{proof}
For a fixed grid, Lemma~\ref{app:interval-gap} gives
\begin{equation*}
\sup_\mu D_\mu(\pi_{\boldsymbol t})
=\max_{1\le j\le n}G(t_{j-1},t_j).
\end{equation*}
For the reverse inequality implicit in this equality, choose a cell with the largest $G$ and a
two-point distribution approaching its maximizing endpoint distribution from within that cell. This
argument is unaffected by the convention for common endpoints.

Put $\delta=\max_jG(t_{j-1},t_j)>0$. The inequality $G(l,u)\le\delta$, for $0\le l<u$, is equivalent to
\begin{equation*}
\sqrt{2u+\delta}\le\sqrt{2l+\delta}+2\sqrt{\delta}.
\end{equation*}
Applying this to consecutive intervals and adding yields
\begin{equation*}
\sqrt{2+\delta}\le(2n+1)\sqrt{\delta},
\end{equation*}
and hence $\delta\ge1/[2n(n+1)]$.
The grid~\eqref{app:eq-grid} attains this value by the computation in Theorem~\ref{app:outcome-bound}.

If equality holds in the minimax bound, every step in the preceding sum is an equality. Therefore
$\sqrt{2t_j+\delta}=(2j+1)\sqrt{\delta}$ for each $j$, which gives exactly~\eqref{app:eq-grid}.
\end{proof}

\begin{remark}\label{app:minimax-scope}
A partition chosen for a particular $\mu$ can improve on the fixed-grid bound. Measurements outside
the spectral algebra are governed by the equality conditions of Theorem~\ref{meas:equality}.
\end{remark}

\subsection{Variance and scalar quantization}

\begin{proposition}[Variance identity]\label{app:variance}
For every finite measurable partition $\pi$,
\begin{equation}\label{app:eq-variance}
D_\mu(\pi)
=
\sum_i
\frac{w_i\,\operatorname{Var}_i(t)}
{\sqrt{\mathbb E_i(t^2)}+\mathbb E_i(t)}.
\end{equation}
A summand with zero denominator is defined as zero.
If $\mu$ is supported on $[a,b]\subset(0,1]$, then
\begin{equation}\label{app:eq-variance-bounds}
\frac1{2b}\sum_iw_i\operatorname{Var}_i(t)
\le D_\mu(\pi)
\le\frac1{2a}\sum_iw_i\operatorname{Var}_i(t).
\end{equation}
\end{proposition}

\begin{proof}
For $m_i=\mathbb E_i(t)$ and $r_i=\sqrt{\mathbb E_i(t^2)}$,
\begin{equation*}
r_i-m_i
=\frac{r_i^2-m_i^2}{r_i+m_i}
=\frac{\operatorname{Var}_i(t)}{r_i+m_i}
\end{equation*}
whenever $r_i+m_i>0$. If the denominator is zero, $t=0$ almost surely on the cell and its
contribution vanishes.
On $[a,b]$, the denominator lies between $2a$ and $2b$.
\end{proof}

The same variances quantify the error of the projection tests in Theorem~\ref{rig:testing}. For the
spectral projections~$e_i\le q$ above, $|pe_i|=xe_i$. Hence
\begin{equation}\label{app:testing-error}
 \varphi_p(q)-\sum_i F(\varphi_p,\varphi_{e_i})^2
 =\frac{\beta}{\alpha}\sum_i w_i\operatorname{Var}_i(t).
\end{equation}
Indeed, the two terms on the left are~$\beta/\alpha$ times the weighted sums of~$\mathbb E_i(t^2)$
and~$\mathbb E_i(t)^2$, respectively. Comparing with~\eqref{app:eq-variance} shows why cells near
zero require particular care for fidelity approximation. There the denominator
in~\eqref{app:eq-variance} can be arbitrarily small.

\subsection{Optimal cells for a given spectral law}

Define~$D_n(\mu)=\inf_{|\pi|\le n}D_\mu(\pi)$, counting nonnull cells. On the spectral algebra in
the~$q$-corner the likelihood ratio is proportional to~$t^2$, so one expects interval cells as in
classical likelihood-ratio quantization~\cite{Tsitsiklis}. The particular loss here determines both
the cell representatives and the position of each boundary.

\begin{proposition}[Optimal spectral cells]\label{app:scalar-quantization}
For~$0\le t\le1$ and~$r>0$, set~$d(t,r)=(t-r)^2/(2r)$. Put~$d(0,0)=0$ and~$d(t,0)=+\infty$ for~$t>0$. Then
\begin{equation}\label{app:eq-quantization}
 D_n(\mu)=\min_{0\le r_1\le\cdots\le r_n\le1}
 \int_{[0,1]}\min_i d(t,r_i)\,d\mu(t).
\end{equation}
There is an optimal interval partition. Each nonnull cell has representative~$\sqrt{\mathbb
E_i(t^2)}$, and consecutive distinct positive representatives~$r,s$ have boundary~$\sqrt{rs}$. A
representative equal to zero serves only the point zero. In particular,~$D_n(\mu)=0$ exactly
when~$\mu$ is supported on at most~$n$ points.
\end{proposition}

\begin{proof}
The cost integrated over a cell of mass~$w$ and conditional second moment~$z$
is~$w(z/(2r)+r/2-\mathbb E_i(t))$. Its minimum occurs at~$r=\sqrt z$, including~$z=0$ under the
stated convention. For fixed representatives the best assignment minimizes the integrand pointwise.
These two minimizations give~\eqref{app:eq-quantization}, initially with an infimum. The extended
cost is lower semicontinuous, so Fatou's lemma and compactness give attainment.

For~$0<r<s$,
\begin{equation*}
 d(t,r)-d(t,s)=\frac{s-r}{2rs}(t^2-rs).
\end{equation*}
Thus one can choose interval cells, assigning boundary points to either minimizing neighbor and
discarding duplicate or unused representatives. Reoptimizing on each nonnull cell cannot decrease a
global minimum, so the representatives are its root mean squares. The zero-loss criterion follows
since~$d(t,r)=0$ exactly at~$t=r$.
\end{proof}

The same scalar problem controls all measurements commuting with~$q$, even if their atoms do not
commute with~$|pq|$. The only extra choice is whether to reserve an outcome for~$q^\perp$.

\begin{theorem}[A fixed budget of compatible outcomes]\label{app:compatible-budget}
Let~$B_m(p,q)$ be the infimum of~$\BC_{\EE}(p,q)-F(\varphi_p,\varphi_q)$ over~$q$-compatible
projective measurements with at most~$m$ outcomes. This infimum is attained in~$A_{p,q}$.
With~$\gamma=\tau(pq^\perp)/\beta$,
\begin{equation}\label{app:budget}
 \sqrt{\alpha/\beta}\,B_m(p,q)
 =\min_{0\le r_1\le\cdots\le r_m\le\infty}
 \left\{\int\min_i d(t,r_i)\,d\mu(t)+\frac{\gamma}{2r_m}\right\}.
\end{equation}
Here~$d(t,\infty)=+\infty$, $\gamma/\infty=0$ and~$0/0=0$, while a positive number divided by zero
is~$+\infty$. For~$m\ge2$,
\begin{equation}\label{app:sandwich}
 D_m(\mu)\le\sqrt{\alpha/\beta}\,B_m(p,q)\le D_{m-1}(\mu).
\end{equation}
\end{theorem}

\begin{proof}
Allow zero outcomes temporarily. Write~$e_i=f_i+g_i$ with~$f_i\le q$ and~$g_i\le q^\perp$. In~$qMq$,
the trace-preserving expectation of~$f_i$ onto the algebra generated by~$x=|pq|$ has the
form~$h_i(x)$, where~$h_i\ge0$ and~$\sum_i h_i=1$ almost everywhere. Then
\begin{equation*}
 b_i=\beta\int h_i\,d\mu,\qquad
 a_i=\beta\int t^2 h_i(t)\,d\mu(t)+\tau(pg_i).
\end{equation*}
For each outcome minimize~$a_i/(2r_i)+r_i b_i/2$ over~$r_i>0$ to obtain~$\sqrt{a_i b_i}$ as an
infimum. After subtracting~$\tau(x)$ and dividing by~$\beta$, the expression to minimize is
\begin{equation*}
 \int\sum_i h_i(t)d(t,r_i)\,d\mu(t)+
 \sum_i\frac{\tau(pg_i)}{2\beta r_i}.
\end{equation*}
For fixed ordered positive representatives this is bounded below by the objective
in~\eqref{app:budget}. The bound is attained by using spectral cells of least cost and adding all
of~$q^\perp$ to the last outcome.

The extended objective is lower semicontinuous on the compact ordered product of~$[0,\infty]$, so it
has a minimizer. For such a minimizer assign each~$t$ to a least-cost cell, breaking ties by index,
and again add~$q^\perp$ to the last outcome. A zero representative on a nonnull cell forces~$a_i=0$,
and an infinite one forces~$b_i=0$. The corresponding overlap is zero in each case. On all other
cells the arithmetic--geometric mean bound applies. Thus this measurement has scaled loss at most
the extended minimum, proving equality and attainment. Finally~$r>1$ can be clipped to one without
increasing~$d(t,r)$. Dropping the penalty gives the lower bound in~\eqref{app:sandwich}, and
reserving the last outcome for~$q^\perp$ gives the upper bound.
\end{proof}

In particular, if the support of~$\mu$ has exactly~$k$ points, the smallest number of compatible
outcomes attaining fidelity is~$k$ when~$\gamma=0$ and~$k+1$ when~$\gamma>0$. Indeed, zero integral
in~\eqref{app:budget} requires a representative at each support point, and positive~$\gamma$
requires an additional infinite representative. These choices also suffice.

\begin{theorem}[A sharp approximation order]\label{app:lower-bound}
Suppose $\mu$ is the uniform probability measure on $[a,b]$ with
$0<a<b\le1$. For every measurable partition $\pi$ with at most $n$ nonnull cells,
\begin{equation}\label{app:eq-lower}
D_\mu(\pi)\ge\frac{(b-a)^2}{24b\,n^2}.
\end{equation}
Consequently, every associated spectral measurement satisfies
\begin{equation*}
\BC_{\EE_\pi}(p,q)-F(\varphi_p,\varphi_q)
\ge
\sqrt{\frac{\beta}{\alpha}}\,
\frac{(b-a)^2}{24b\,n^2}.
\end{equation*}
Together with Theorem~\ref{app:outcome-bound}, this proves that the order $n^{-2}$ cannot be
improved uniformly within finite spectral measurements.
\end{theorem}

\begin{proof}
Let $\ell=b-a$ and put $c_i=\mathbb E_i(t)$. The weighted sum of the conditional variances is
\begin{equation*}
V(\pi):=\sum_iw_i\operatorname{Var}_i(t)
 =\frac1\ell\sum_i\int_{B_i\cap[a,b]}(t-c_i)^2\,dt.
\end{equation*}
Replacing the assigned center at each point by a nearest one gives
\begin{equation*}
V(\pi)\ge
\frac1\ell\int_a^b\min_i(t-c_i)^2\,dt.
\end{equation*}
Order the distinct centers and intersect their one-dimensional Voronoi cells with $[a,b]$. These are
intervals $J_1,\ldots,J_k$, with $k\le n$, whose lengths $\ell_i$ sum to $\ell$. For every interval
$J$ of length $h$ and every real $c$,
\begin{equation*}
\int_J(t-c)^2\,dt\ge\frac{h^3}{12},
\end{equation*}
as follows by centering the interval at its midpoint and expanding the square. Therefore
\begin{equation*}
V(\pi)
\ge\frac1{12\ell}\sum_{i=1}^k\ell_i^3
\ge\frac{\ell^2}{12k^2}
\ge\frac{\ell^2}{12n^2}.
\end{equation*}
The middle inequality is Jensen's inequality for the convex function $s^3$.
Combining this estimate with the lower bound in~\eqref{app:eq-variance-bounds}
proves~\eqref{app:eq-lower}. Equation~\eqref{app:eq-deficit} gives the assertion about measurement
overlaps.
\end{proof}

\begin{example}\label{app:uniform-realization}
The spectral distributions in Theorem~\ref{app:lower-bound} occur for projection pairs. Equip
\begin{equation*}
M=L^\infty([a,b])\overline\otimes M_2(\C)
\end{equation*}
with the product of normalized Lebesgue measure and the normalized matrix trace, and set
\begin{equation*}
p(t)=\begin{pmatrix}1&0\\0&0\end{pmatrix},
\qquad
q(t)=
\begin{pmatrix}
t^2&t\sqrt{1-t^2}\\
t\sqrt{1-t^2}&1-t^2
\end{pmatrix}.
\end{equation*}
Then $\alpha=\beta=1/2$ and $|pq|(t)=tq(t)$.
Its distribution in $qMq$ is uniform on $[a,b]$, so the lower bound applies to every finite
measurable partition of this spectral variable.
\end{example}

\begin{remark}\label{app:lower-scope}
Example~\ref{meas:continuous-example} has a continuous nonzero angle spectrum but admits an exact
three-atom projective measurement outside the spectral algebra. By~\eqref{app:sandwich}, the same
lower bound for a uniform law holds for every~$q$-compatible measurement with at most~$n$ outcomes,
counting the entire measurement. The example shows why that restriction matters.
\end{remark}

\subsection{The cost of choosing the grid in advance}

Away from zero a continuous positive density gives a cell loss of cubic order in the interval
length, as in high-resolution estimates for divergence loss~\cite{Poor}. At zero even the uniform
law on~$[0,1]$ gives a loss of~$h^2(1/\sqrt3-1/2)$ on~$[0,h]$. The change of variable~$y=\sqrt t$
will allow us to control this endpoint uniformly over all laws.

\begin{theorem}[Adaptive minimax constant]\label{app:adaptive}
Let~$\mu_0$ have density~$1/(2\sqrt t)$ on~$(0,1)$. Then
\begin{equation}\label{app:adaptive-rate}
 \lim_{n\to\infty}n^2D_n(\mu_0)
 =\lim_{n\to\infty}n^2\sup_\mu D_n(\mu)=\frac16,
\end{equation}
where the supremum runs over all probability laws on~$[0,1]$. If~$\mu$ has a continuous strictly
positive density~$f$ on~$[a,b]\subset(0,1]$ and is supported there, then
\begin{equation}\label{app:local-asymptotic}
 \lim_{n\to\infty} n^2D_n(\mu)
 =\frac1{24}\left(\int_a^b (f(t)/t)^{1/3}\,dt\right)^3 .
\end{equation}
\end{theorem}

\begin{proof}
\emph{Local estimate.}
Extend the definition of the loss to finite measures by homogeneity. For an
interval~$I\subseteq[a,b]$ of length~$h$, set~$J(I)=\min_r\int_I d(t,r)f(t)\,dt$. Its minimizing
representative belongs to~$\overline I$. The minimum of~$\int_I(t-r)^2\,dt$ is~$h^3/12$, attained at
the midpoint. Hence
\begin{equation*}
 \frac{\inf_I f}{24\sup I}\,h^3
 \le J(I)\le\frac{\sup_I f}{24\inf I}\,h^3 .
\end{equation*}
Intersect the cells of an optimal interval partition with~$[a,b]$ and discard null intersections.
The bound just proved and~$D_n(\mu)\le1/[2n(n+1)]$ from~\eqref{app:eq-minimax} show that the largest
remaining length is~$O(n^{-2/3})$. With~$w(t)=(f(t)/t)^{1/3}$, uniform continuity and positivity
give
\begin{equation*}
 J(I)=\frac{1+o(1)}{24}\left(\int_I w(t)\,dt\right)^3
\end{equation*}
uniformly as the mesh tends to zero. Jensen's inequality gives the lower limit
in~\eqref{app:local-asymptotic}. Dividing the interval into~$n$ pieces of equal~$w$-integral gives
the upper limit.

\emph{A lower bound at the singular endpoint.}
Restricting~$\mu_0$ to~$[\varepsilon^2,1]$ can only decrease the integral
in~\eqref{app:eq-quantization}. By~\eqref{app:local-asymptotic} this restriction gives
\begin{equation*}
 \liminf_{n\to\infty} n^2D_n(\mu_0)
 \ge\frac{1}{24}\left(2^{-1/3}\int_{\varepsilon^2}^1 t^{-1/2}\,dt\right)^3
 =\frac{(1-\varepsilon)^3}{6}.
\end{equation*}

\emph{An upper bound uniform in the law.}
Fix~$0<\varepsilon<1/2$. Spend~$m=\lceil2\varepsilon n\rceil$ cells on~$[0,\varepsilon^2)$, using
the grid~\eqref{app:eq-grid} scaled by~$\varepsilon^2$. Its loss per unit mass is at
most~$\varepsilon^2/[2m(m+1)]\le1/(8n^2)$. On the remaining interval use~$y=\sqrt t$. For large~$n$,
put~$k=n-m-2>0$ and~$h=(1-\varepsilon)/k$. Take the two endpoints~$\varepsilon,1$ and the~$k$ points
\begin{equation*}
 z_j=\varepsilon+(j+U)h,\qquad 0\le j<k,
\end{equation*}
where~$U$ is uniform on~$[0,1]$. For fixed~$y$, choose a nearest point~$z$ in this set. On the
infinite shifted lattice the signed error is uniform on~$[-h/2,h/2]$. Replacing exterior points by
the endpoints can only decrease the distance. Thus~$|y-z|\le h/2$ and~$\mathbb E_U(y-z)^2\le
h^2/12$. With representative~$r=z^2$ we have
\begin{equation*}
 d(t,r)=\tfrac12(y-z)^2(1+y/z)^2
 \le\tfrac12(2+h/(2\varepsilon))^2(y-z)^2 .
\end{equation*}
Integrating over the law and averaging over the shift gives a deterministic choice with loss per
unit mass on this part at most~$(2+h/(2\varepsilon))^2h^2/24$. The total loss is bounded by the
larger of the two per-mass bounds. Consequently
\begin{equation*}
 \limsup_{n\to\infty} n^2\sup_\mu D_n(\mu)
 \le\frac{(1-\varepsilon)^2}{6(1-2\varepsilon)^2}.
\end{equation*}
Letting~$\varepsilon\downarrow0$ in the two bounds proves~\eqref{app:adaptive-rate}.
\end{proof}

Every law~$\mu$ occurs in the construction of Example~\ref{app:uniform-realization} upon replacing
normalized Lebesgue measure by~$\mu$ on~$[0,1]$. The bounds in~\eqref{app:sandwich} therefore give
the same asymptotic constant~$1/6$ for the worst scaled compatible
loss~$\sqrt{\alpha/\beta}\,B_m(p,q)$, with~$m$ in place of~$n$. The fixed-grid constant
in~\eqref{app:eq-minimax} is~$1/2$.

\section{Projective measurements without a support constraint}\label{pvm:section}

A spectral measurement assigns one outcome to each cell in the~$q$-corner. A general projective
measurement in~$W^*(p,q)$ can use a \emph{pair} of outcomes on a two-dimensional fiber, and either
outcome can be used again on other fibers. We show that~$m$ outcomes can in this way distinguish on
the order of~$m^2$ angle cells.

Fix nonzero projections~$p,q$ and an integer~$m\ge1$. For a unital von Neumann algebra~$P$
between~$N=W^*(p,q)$ and~$M$, write
\begin{equation*}
 E_m(P;p,q)=\inf_{\substack{\EE\subseteq\PP(P)\\|\EE|\le m}}
 \bigl(\BC_{\EE}(p,q)-F(\varphi_p,\varphi_q)\bigr),
\end{equation*}
where~$\EE$ ranges over projective measurements. We continue to assume a faithful normal tracial
state on~$M$.

\begin{theorem}[Sharp projective approximation order]\label{pvm:main}
There is an absolute constant~$K$ such that for~$m\ge2$,
\begin{equation}\label{pvm:upper}
 E_m(M;p,q)\le E_m(N;p,q)
 \le K\sqrt{\frac{\min(\alpha,\beta)}{\max(\alpha,\beta)}}\,m^{-4}.
\end{equation}
There is a fixed pair in a finite tracial algebra~$M=N$ and a constant~$k_0>0$ for
which~$E_m(M;p,q)\ge k_0m^{-4}$ for every~$m\ge2$. There exists a finite projective measurement
in~$N$ attaining fidelity if and only if~$|pq|$ has finite spectrum.
\end{theorem}

\subsection{Two outcomes on a matrix fiber}

For~$r>0$ put~$H_r=(p/r+rq)/2$. The scalar variational identity for~$\sqrt{a_i b_i}$ gives
\begin{equation}\label{pvm:tangent}
 \sqrt{\alpha\beta}\,\BC_{\EE}(p,q)
 =\inf_{r_i>0}\sum_i\tau(e_iH_{r_i}).
\end{equation}
A single parameter~$r_i$ belongs to an entire outcome, including all fibers on which that outcome
occurs. Fixing the parameters makes the objective linear in the projections. We
call~$\sum_i\sqrt{\tau(pe_i)\tau(qe_i)}-\tau(|pq|)$ the unnormalized loss. On a central cut of~$N$
we use this expression with the projections restricted to that cut and the trace left unscaled.

\begin{lemma}[Two-parameter loss]\label{pvm:two}
On the fiber~\eqref{ctx:Halmos-form} with~$0<c<1$, let~$0<r\le s$ and set
\begin{equation*}
 u=\frac{1+rs}{r+s},\qquad w=\frac{4rs}{(r+s)^2}.
\end{equation*}
For the ordinary matrix trace, the minimum over all projections~$e$ is
\begin{align}
 L(c;r,s)&=\min_e\Tr\bigl(eH_r+(1-e)H_s\bigr)-c\notag\\
 &=\frac{(u-c)^2}{u-wc+\sqrt{1-w}\sqrt{u^2-wc^2}}.\label{pvm:loss}
\end{align}
In particular,~$L(c;r,s)\ge d(c,u)$. If~$r\le1/3$ and~$s\ge1$, then~$L(c;r,s)\le8(c-u)^2/u$.
\end{lemma}

\begin{proof}
For~$r<s$ the minimum is attained at the negative spectral projection of
\begin{equation*}
 H_r-H_s=\frac{s-r}{2rs}(p-rs\,q).
\end{equation*}
The matrix~$p-rs\,q$ has trace~$1-rs$ and determinant~$-rs(1-c^2)$, so its negative eigenvalue is
\begin{equation*}
 \tfrac12\bigl(1-rs-\sqrt{(1+rs)^2-4rs\,c^2}\bigr).
\end{equation*}
Adding the corresponding contribution to~$\Tr H_s-c$ gives
\begin{equation*}
 L(c;r,s)=\frac{u-wc-\sqrt{1-w}\sqrt{u^2-wc^2}}{w}.
\end{equation*}
This also holds for~$r=s$, when the minimized expression is independent of~$e$. Since~$u\ge\sqrt w$
and~$c<1$, we have~$u-wc>0$. Rationalizing yields~\eqref{pvm:loss}. Its denominator is at most~$2u$.
If~$r/s\le1/3$, then~$w\le3/4$ and~$u-wc\ge u(1-\sqrt w)\ge u/8$, proving the upper estimate.
\end{proof}

\subsection{A lower bound and exact attainment}

\begin{proof}[Proof of Theorem~\ref{pvm:main}, lower bound and attainment]
Use the measure~$\nu$ in~\eqref{meas:fibres}. Pad a measurement with zero projections to reach~$m$
outcomes. On almost every generic fiber at most two outcomes are nonzero. A single occupied outcome
is covered by taking~$r=s$ in Lemma~\ref{pvm:two}. For any choice of the parameters
in~\eqref{pvm:tangent}, the loss on the fiber is therefore at least
\begin{equation*}
 \min_{1\le i\le j\le m}d\left(c,\frac{1+r_ir_j}{r_i+r_j}\right).
\end{equation*}
Centers above one can be clipped to one, decreasing the scalar loss. On the commuting part each
scalar contribution to the linear objective is at least the corresponding contribution
to~$\tau(|pq|)$ by the arithmetic--geometric mean inequality. The number of distinct centers after
clipping is at most~$\lfloor m^2/4\rfloor+1$. Indeed,~$u-1=(1-r)(1-s)/(r+s)$, so a center below one
requires a pair on opposite sides of one. If there are~$j$ parameters below one, there are at
most~$j(m-j)$ such pairs. Integrating and then taking infima gives
\begin{equation}\label{pvm:lower}
 \sqrt{\alpha\beta}\,E_m(N;p,q)\ge D_{b_m}(\nu),\qquad b_m=\lfloor m^2/4\rfloor+1,
\end{equation}
using the homogeneous definition for a finite measure, with zero loss for the zero measure.

In Example~\ref{app:uniform-realization} choose~$0<a<b<1$. There~$M=N$, since~$C(t)=t1$ generates
the center and the two projections give the matrix units. Moreover~$\nu$ is half the uniform
probability law, and~$\sqrt{\alpha\beta}=1/2$. The lower bound~\eqref{app:eq-lower} gives
\begin{equation*}
 E_m(M;p,q)\ge\frac{(b-a)^2}{24b\,b_m^2}.
\end{equation*}
Since~$b_m\le m^2$, this proves the stated lower bound. For an arbitrary pair, zero loss
in~\eqref{pvm:lower} requires~$\nu$ to be supported on a finite set by
Proposition~\ref{app:scalar-quantization}. Faithfulness then forces~$C$ to have finite spectrum
on~$g$. Since~$|pq|=Cq$ there and the commuting part contributes at most zero and one,~$|pq|$ has
finite spectrum. The converse is Theorem~\ref{meas:compatible}.
\end{proof}

\subsection{Reusing outcomes across angle intervals}

The upper bound requires a family of parameters whose pairwise centers cover the spectrum
efficiently. Hyperbolic coordinates turn the pairing rule into addition. If~$r=\tanh a$ and~$s=\coth
b$ with~$a,b>0$, then
\begin{equation*}
 \frac{1+rs}{r+s}=\tanh(a+b).
\end{equation*}
One parameter will choose a coarse interval and the other a position within it.

\begin{proof}[Proof of Theorem~\ref{pvm:main}, upper bound]
Let~$R=2^k$ with~$k\ge1$. For~$j=2,\ldots,4k$, put~$\delta=2^{-j}$ and use the two bands
\begin{equation*}
 [\delta,2\delta],\qquad [1-2\delta,1-\delta].
\end{equation*}
Assign each shared endpoint to one band. These bands cover~$[R^{-4},1-R^{-4}]$. On either band
set~$\ell=2^{k-\lfloor j/4\rfloor}\ge R\delta^{1/4}$ and write~$[v,v+H]$ for its range in the
coordinate~$\operatorname{arctanh} c$. Use the~$2\ell$ parameters
\begin{equation*}
 r_i=\tanh\!\left(\frac{(i+1/2)H}{\ell^2}\right),\qquad
 s_h=\coth\!\left(v+\frac{hH}{\ell}\right),
 \qquad 0\le i,h<\ell .
\end{equation*}
Their~$\ell^2$ centers correspond to the midpoints of the equal subintervals in the new coordinate.
On the lower band~$H\le4\delta/3$, since~$c\le1/2$. On the upper band~$H\le\log 2$ by integration
of~$(1-c^2)^{-1}\le(1-c)^{-1}$. Thus~$H\le\log 2$ on either band, and~$(\ell-1/2)/\ell^2\le1/2$
gives~$r_i\le1/3$ and~$s_h>1$.

In a subinterval with center~$u$, we have~$u\ge\delta$ and~$|c-u|\le2\delta/\ell^2$. Indeed, the
derivative of~$\tanh$ is at most one on the lower band and at most~$4\delta$ on the upper band.
Lemma~\ref{pvm:two} bounds the loss per fiber by
\begin{equation*}
 L(c;r_i,s_h)\le 8(c-u)^2/u\le32\delta/\ell^4\le32R^{-4}.
\end{equation*}
Assign internal boundary points to the interval on their right. Use distinct outcome indices for
distinct bands and for the two families within a band. On each subinterval assign the negative
spectral projection of~$H_{r_i}-H_{s_h}$ to the outcome indexed by~$i$ in the first family and its
complement to the outcome indexed by~$h$ in the second. All choices are Borel functions of~$c$. For
each outcome sum its projections over the disjoint central cuts on which it occurs. This gives
mutually orthogonal projections summing to the unit of the band. By~\eqref{pvm:tangent}, the overlap
of this measurement is bounded above by the linear objective for the displayed parameters, even
after this grouping. It is the fixed-parameter objective that adds over the subintervals. Separate
bands have disjoint outcome labels, so their actual losses add as well.

Use separate outcomes on the two tails. Below~$R^{-4}$, measure~$q$ and its complement on the tail.
If its~$\nu$-mass is~$b$, the unnormalized overlap is~$\sqrt{b\int_{\rm tail}c^2\,d\nu}\le bR^{-4}$.
Above~$1-R^{-4}$, the whole tail as one outcome has unnormalized loss~$\int_{\rm tail}(1-c)\,d\nu\le
b'R^{-4}$, where~$b'$ is its mass. The four commuting pieces give zero loss with at most four more
outcomes. Drop all zero projections.

For both bands together at each scale the number of outcomes is at most~$4\ell$. Since
\begin{equation*}
 \sum_{j=2}^{4k}2^{k-\lfloor j/4\rfloor}
 \le 2R+4R\sum_{h=1}^{\infty}2^{-h}=6R,
\end{equation*}
the total is at most~$24R+7$. The unnormalized loss is at most~$32R^{-4}\nu((0,1))$. For~$m\ge55$
choose the largest dyadic~$R$ with~$24R+7\le m$. Then~$R> (m-7)/48\ge m/55$. For~$2\le m<55$,
measuring the smaller-trace projection and its complement (if nonzero) already bounds the overlap
by~$\sqrt{\min(\alpha,\beta)/\max(\alpha,\beta)}$. Division by~$\sqrt{\alpha\beta}$ in the first
case and~\eqref{meas:fibres} prove~\eqref{pvm:upper}, for instance with~$K=32\cdot55^4$.
\end{proof}

The lower bound uses the restriction to two-dimensional fibers and applies to all projective
measurements when~$M=N$. Enlarging the algebra can change exact attainment. In
Example~\ref{meas:continuous-example} three outcomes attain fidelity in~$M$, while no finite
projective measurement does so in~$W^*(p,q)$. Proposition~\ref{meas:three-effects} shows why general
positive effects have a different outcome count.

\section{Common contexts and commuting projections}
\label{ctx:section}

A common commutative context increases the fidelities between the trace state and a finite family of
projection states. Conditional expectation expresses this increase in terms of positive
contractions. Rounding these contractions to projections relates the fidelity defect to
approximation by commuting projections in the tracial $L^2$ norm.

Throughout this section, $(M,\tau)$ is a finite von Neumann algebra with
faithful normal tracial state, and
$\|x\|_2=\tau(x^*x)^{1/2}$. For a unital von Neumann subalgebra
$N\subseteq M$, let $E_N:M\to N$ be the trace-preserving conditional
expectation. We use its extension as the orthogonal projection from
$L^2(M,\tau)$ onto $L^2(N,\tau)$.

\subsection{The radial fidelity defect}

The weighted radial fidelity defect $\eta_N(p)$ can be compared with the squared distances $V_N(p)$
to the subalgebra and $R_N(p)$ to its projections.

\begin{definition}\label{ctx:defect-definition}
For $p\in\PP(M)$ and a unital von Neumann subalgebra $N\subseteq M$,
define
\begin{equation}\label{ctx:defect}
 \eta_N(p):=\tau\bigl(E_N(p)^{1/2}-E_N(p)\bigr),
 \qquad
 V_N(p):=\|p-E_N(p)\|_2^2.
\end{equation}
We also write
\begin{equation*}
 R_N(p):=\inf_{e\in\PP(N)}\|p-e\|_2^2.
\end{equation*}
These quantities are defined at $p=0$ as well as at nonzero projections.
\end{definition}

\begin{proposition}\label{ctx:radial-identity}
Let $p\ne0$ and $r=\tau(p)$. Then
\begin{equation}\label{ctx:radial-gap}
 \eta_N(p)
 =\sqrt r\bigl[
 F(\varphi_p|_N,\tau|_N)-F(\varphi_p,\tau)\bigr].
\end{equation}
Moreover, $\eta_N(p)\ge0$, and if $N\subseteq N_1$, then
$\eta_{N_1}(p)\le\eta_N(p)$.
\end{proposition}

\begin{proof}
The density of $\varphi_p|_N$ relative to $\tau|_N$ is $E_N(p)/r$.
Consequently,
\begin{equation*}
 F(\varphi_p|_N,\tau|_N)
 =\frac{\tau(E_N(p)^{1/2})}{\sqrt r}.
\end{equation*}
Since $F(\varphi_p,\tau)=\sqrt r$ and $\tau(E_N(p))=r$, this gives~\eqref{ctx:radial-gap}.
Positivity follows from $0\le E_N(p)\le1$.
The monotonicity assertion follows from monotonicity of fidelity under
restriction. Equivalently, it follows by applying operator concavity of the
square root to $E_N(E_{N_1}(p))=E_N(p)$ and then taking the trace.
\end{proof}

\begin{theorem}[Variance and spectral rounding]\label{ctx:rounding}
For every projection $p$ and every unital von Neumann subalgebra $N$, put
$a=E_N(p)$ and $e=1_{[1/2,1]}(a)$. Then
\begin{align}
 V_N(p)&=\tau(a-a^2),\label{ctx:variance-identity}\\
 R_N(p)&=\|p-e\|_2^2
       =\tau\bigl(\min\{a,1-a\}\bigr),\label{ctx:rounding-identity}\\
 \tfrac12 V_N(p)&\le\eta_N(p)\le\sqrt{V_N(p)},\label{ctx:variance-bounds}\\
 R_N(p)&\le(1+\sqrt2)\eta_N(p),
 \qquad R_N(p)\le2V_N(p).\label{ctx:rounding-bounds}
\end{align}
In particular, $\eta_N(p)=0$ if and only if $p\in N$.
The constants $2$ in $V_N(p)\le2\eta_N(p)$ and
$1+\sqrt2$ in~\eqref{ctx:rounding-bounds} are optimal. The constant $1$
in the upper bound of~\eqref{ctx:variance-bounds}, and the constant $2$ in
$R_N(p)\le2V_N(p)$, are also optimal.
\end{theorem}

\begin{proof}
Orthogonality of conditional expectation gives
\begin{equation*}
 \|p-a\|_2^2=\tau(p)-\tau(a^2)=\tau(a-a^2).
\end{equation*}
For a projection $f\in N$, traciality and the defining property of $E_N$
give
\begin{equation*}
 \|p-f\|_2^2=\tau(a)+\tau\bigl((1-2a)f\bigr).
\end{equation*}
If $h=h^*\in N$ and $f$ is a projection, then
$\tau(hf)\ge-\tau(h_-)$, with equality for the negative spectral projection
of $h$, allowing either choice on its kernel. Applying this observation to
$h=1-2a$ proves~\eqref{ctx:rounding-identity} and the optimality of $e$.

For $0\le t\le1$, let $g(t)=\sqrt t-t$. The scalar inequalities
\begin{equation}\label{ctx:scalar-estimates}
 \begin{aligned}
 t-t^2&\le2g(t),\qquad&
 g(t)^2&\le t-t^2,\\
 \min\{t,1-t\}&\le(1+\sqrt2)g(t),\qquad&
 \min\{t,1-t\}&\le2(t-t^2).
 \end{aligned}
\end{equation}
imply the stated bounds by functional calculus and Cauchy--Schwarz for
$\tau$. For completeness, the first inequality follows from
$t-t^2=\sqrt t(1+\sqrt t)g(t)$, and the second from
$(1-\sqrt t)^2\le1-t$. For the third inequality, the ratio of its left
side to $g(t)$ is
\begin{equation*}
 \frac{\sqrt t}{1-\sqrt t}\quad(0<t\le1/2),
 \qquad
 1+\frac1{\sqrt t}\quad(1/2\le t<1).
\end{equation*}
It is maximized at $t=1/2$, where it equals $1+\sqrt2$.
The last inequality is immediate on the two intervals separated by $1/2$.
The characterization of zero defect follows from~\eqref{ctx:variance-bounds}
and~\eqref{ctx:variance-identity}.

To verify the constants, take $N=\C1$, so $a=r1$ when
$\tau(p)=r$. As $r\uparrow1$,
\begin{equation*}
 \frac{V_N(p)}{\eta_N(p)}=\sqrt r(1+\sqrt r)\longrightarrow2,
\end{equation*}
whereas $\eta_N(p)/\sqrt{V_N(p)}\to1$ as $r\downarrow0$.
Such traces occur for projections in a diffuse finite abelian algebra.
At $r=1/2$,
\begin{equation*}
 R_N(p)=\tfrac12,
 \qquad V_N(p)=\tfrac14,
 \qquad \eta_N(p)=\tfrac{\sqrt2-1}{2},
\end{equation*}
which gives equality in both rounding bounds. This last example already
occurs for a rank-one projection in $M_2(\C)$ with normalized trace.
\end{proof}

\subsection{Finite common contexts}

For a tuple $\mathbf p=(p_1,\ldots,p_m)$ of projections, define
\begin{align}
 \Delta_M(\mathbf p)
 &:=\inf_{\substack{A\subseteq M\ \mathrm{unital}\\A\ \mathrm{abelian}}}
       \sum_{j=1}^m\eta_A(p_j),\label{ctx:Delta-definition}\\
 D_M(\mathbf p)
 &:=\inf_{\substack{e_1,\ldots,e_m\in\PP(M)\\
                         [e_i,e_j]=0\ \mathrm{for\ all}\ i,j}}
       \sum_{j=1}^m\|p_j-e_j\|_2^2.\label{ctx:D-definition}
\end{align}
The infimum in~\eqref{ctx:Delta-definition} is taken over von Neumann
subalgebras. A finite-dimensional choice of $A$ is equivalent to a finite
Boolean context. Approximation by commuting operators in normalized
Hilbert--Schmidt norm has been studied
in~\cite{Glebsky2010AlmostCommuting,FilonovKachkovskiy2010HilbertSchmidt}.
The quantity $\Delta_M$ measures the least total radial fidelity defect of a common context. The
quantity $D_M$ measures the best commuting projection approximation.

\begin{proposition}[Finite approximation of a common context]
\label{ctx:finite-approximation}
Let $A\subseteq M$ be unital and abelian. For each integer $n\ge1$,
there is a finite-dimensional unital subalgebra $B\subseteq A$ with at
most $n^m$ atoms such that
\begin{equation}\label{ctx:finite-approximation-bound}
 0\le\sum_{j=1}^m\eta_B(p_j)-\sum_{j=1}^m\eta_A(p_j)
 \le\frac{m}{2n(n+1)}.
\end{equation}
Consequently, $\Delta_M$ is unchanged if its defining infimum is restricted
to finite Boolean contexts.
\end{proposition}

\begin{proof}
Put $a_j=E_A(p_j)$ and $t_k=k(k+1)/[n(n+1)]$, $0\le k\le n$.
Partition $[0,1]$ into $n$ intervals with endpoints $t_k^2$, choosing
the intervals disjoint and including $1$. Let $B$ be generated by the
corresponding spectral projections of all the $a_j$. Their joint
refinement has at most $n^m$ nonzero atoms. On an atom $f$ of $B$, use
the normalized trace $\tau(\,\cdot\, f)/\tau(f)$ to regard
$X=a_j^{1/2}f$ as a scalar random variable. Its values lie in some
$[t_{k-1},t_k]$, and
\begin{equation*}
 \sqrt{\frac{\tau(a_jf)}{\tau(f)}}
 -\frac{\tau(a_j^{1/2}f)}{\tau(f)}
 =\sqrt{\mathbb E_f(X^2)}-\mathbb E_f(X)
 \le\frac1{2n(n+1)}
\end{equation*}
by Lemma~\ref{app:interval-gap} and the grid calculation in
Theorem~\ref{app:outcome-bound}. Multiply by $\tau(f)$ and sum over
the atoms. Since $E_B(p_j)=E_B(a_j)$, this gives
\begin{equation*}
 0\le\eta_B(p_j)-\eta_A(p_j)\le\frac1{2n(n+1)}.
\end{equation*}
Summation over $j$ proves~\eqref{ctx:finite-approximation-bound}.
\end{proof}

\begin{theorem}[Common contexts and commuting approximation]
\label{ctx:common-comparison}
For every finite tuple of projections,
\begin{equation}\label{ctx:Delta-D}
 \frac{D_M(\mathbf p)}{1+\sqrt2}
 \le\Delta_M(\mathbf p)
 \le\sqrt{mD_M(\mathbf p)}.
\end{equation}
\Needspace{5\baselineskip}
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
\item the projections $p_1,\ldots,p_m$ commute,
\item $D_M(\mathbf p)=0$,
\item $\Delta_M(\mathbf p)=0$,
\item one finite Boolean context has zero defect for every $p_j$.
\end{enumerate}
If the $p_j$ are nonzero, these conditions are also equivalent to the
existence of a single abelian subalgebra whose restriction preserves all
pairwise fidelities in
$\{\tau,\varphi_{p_1},\ldots,\varphi_{p_m}\}$.
\end{theorem}

\begin{proof}
For an abelian $A$, round each $E_A(p_j)$ at $1/2$ as in
Theorem~\ref{ctx:rounding}. The resulting projections lie in $A$ and
commute. Thus
\begin{equation*}
 D_M(\mathbf p)\le(1+\sqrt2)\sum_j\eta_A(p_j).
\end{equation*}
Taking the infimum gives the first inequality in~\eqref{ctx:Delta-D}.
Conversely, let $e_1,\ldots,e_m$ be commuting projections and let
$A=W^*(e_1,\ldots,e_m)$. Orthogonal projection in $L^2$ and~\eqref{ctx:variance-bounds} give
\begin{equation*}
 \sum_j\eta_A(p_j)
 \le\sum_j\|p_j-E_A(p_j)\|_2
 \le\sum_j\|p_j-e_j\|_2
 \le\sqrt{m\sum_j\|p_j-e_j\|_2^2}.
\end{equation*}
Taking the infimum proves the second inequality.

If $D_M(\mathbf p)=0$, choose commuting projection tuples
$\mathbf e^{(k)}$ with $e_j^{(k)}\to p_j$ in $L^2$.
Multiplication is continuous in $L^2$ on operator-norm bounded sets, so
$[p_i,p_j]=0$. Conversely, commuting $p_j$ generate an abelian algebra
with at most $2^m$ atoms, and all its defects vanish. The inequalities~\eqref{ctx:Delta-D} now give
all four equivalences.

For the last assertion, preservation of the fidelities with $\tau$ and~\eqref{ctx:radial-gap} imply
that each $p_j$ belongs to the common algebra.
They therefore commute. If they commute, their densities and the density
$1$ of $\tau$ all belong to $W^*(p_1,\ldots,p_m)$, where the trace formula
for fidelity gives preservation of every pair.
\end{proof}

\subsection{Commutators and continuity}

\begin{proposition}[Commutator bounds]\label{ctx:commutator-bounds}
If $m\ge2$, then
\begin{equation}\label{ctx:commutator-lower}
 \Delta_M(\mathbf p)
 \ge\frac1{4(m-1)}\sum_{1\le i<j\le m}\|[p_i,p_j]\|_2^2.
\end{equation}
For two projections $p,q$, put
\begin{equation*}
 b=pqp+(1-p)q(1-p),\qquad A_p=W^*(p,b).
\end{equation*}
The algebra $A_p$ is abelian, and
\begin{equation}\label{ctx:pinching-upper}
 \Delta_M(p,q)
 \le\eta_{A_p}(q)
 =\tau(\sqrt b)-\tau(q)
 \le\|[p,q]\|_2.
\end{equation}
\end{proposition}

\begin{proof}
For a positive contraction $c$ and $x\in L^2(M,\tau)$,
\begin{equation}\label{ctx:commutator-contraction}
 \|[c,x]\|_2
 =\|[c-\tfrac12 1,x]\|_2
 \le2\|c-\tfrac12 1\|\|x\|_2
 \le\|x\|_2.
\end{equation}
Fix an abelian $A$ and write $a_j=E_A(p_j)$ and $V_j=V_A(p_j)$.
Since the $a_j$ commute,
\begin{equation*}
 [p_i,p_j]=[p_i-a_i,p_j]+[a_i,p_j-a_j],
\end{equation*}
so~\eqref{ctx:commutator-contraction} gives
\begin{equation*}
 \|[p_i,p_j]\|_2^2\le2(V_i+V_j).
\end{equation*}
Summing over the pairs and using $V_j\le2\eta_A(p_j)$ yields
\begin{equation*}
 \sum_{i<j}\|[p_i,p_j]\|_2^2
 \le2(m-1)\sum_jV_j
 \le4(m-1)\sum_j\eta_A(p_j).
\end{equation*}
Taking the infimum over $A$ proves~\eqref{ctx:commutator-lower}.

For the upper bound, $p$ and $b$ commute. Pinching by $p$ is the
trace-preserving conditional expectation onto $\{p\}'\cap M$ and sends
$q$ to $b$. Since $A_p$ is contained in this subalgebra and contains
$b$, we have $E_{A_p}(q)=b$ and $E_{A_p}(p)=p$.
The two off-diagonal corners give
\begin{equation*}
 \|q-b\|_2^2
 =2\|pq(1-p)\|_2^2
 =\|[p,q]\|_2^2.
\end{equation*}
Equation~\eqref{ctx:variance-bounds} proves~\eqref{ctx:pinching-upper}.
\end{proof}

\begin{proposition}[$L^2$ continuity]\label{ctx:L2-continuity}
For every unital abelian $A\subseteq M$ and projections $p,q$,
\begin{equation}\label{ctx:fixed-context-continuity}
 |\eta_A(p)-\eta_A(q)|\le\|p-q\|_2.
\end{equation}
Consequently, if $\mathbf p=(p_1,\ldots,p_m)$ and
$\mathbf q=(q_1,\ldots,q_m)$, then
\begin{align}
 |\Delta_M(\mathbf p)-\Delta_M(\mathbf q)|
 &\le\sum_{j=1}^m\|p_j-q_j\|_2,\label{ctx:Delta-continuity}\\
 |\sqrt{D_M(\mathbf p)}-\sqrt{D_M(\mathbf q)}|
 &\le\left(\sum_{j=1}^m\|p_j-q_j\|_2^2\right)^{1/2}.
 \label{ctx:D-continuity}
\end{align}
\end{proposition}

\begin{proof}
Put $a=E_A(p)$ and $c=E_A(q)$. Complete positivity of $E_A$ gives
\begin{equation*}
 \begin{pmatrix}a&E_A(pq)\\E_A(qp)&c\end{pmatrix}\ge0.
\end{equation*}
Since $A$ is abelian, $|E_A(pq)|\le\sqrt{ac}$. Taking traces yields
\begin{equation*}
 \|\sqrt a-\sqrt c\|_2^2
 =\tau(p)+\tau(q)-2\tau(\sqrt{ac})
 \le\tau(p)+\tau(q)-2\tau(pq)
 =\|p-q\|_2^2.
\end{equation*}
The elements $\sqrt a$ and $\sqrt c$ commute and lie between $0$ and $1$.
Hence $\|1-\sqrt a-\sqrt c\|\le1$, and
\begin{equation*}
 |\eta_A(p)-\eta_A(q)|
 =\bigl|\tau\bigl((\sqrt a-\sqrt c)(1-\sqrt a-\sqrt c)\bigr)\bigr|
 \le\|\sqrt a-\sqrt c\|_2.
\end{equation*}
This proves~\eqref{ctx:fixed-context-continuity}. Summation and the
uniformity in $A$ give~\eqref{ctx:Delta-continuity}. Finally,
$\sqrt{D_M}$ is the distance in $L^2(M,\tau)^m$ to the set of commuting
projection tuples, and distance to a fixed subset is $1$-Lipschitz.
\end{proof}

\subsection{What depends on the ambient algebra?}

For a pair~$p,q$, keep the notation~$N=W^*(p,q)$, $S=|p-q|$ and~$C=|p+q-1|$ of
Section~\ref{meas:angles}. The optimization of the squared distance admits a lower bound against
arbitrary commuting approximants. For the fidelity defect, a useful way to obtain an ambient bound
is to include the complementary events.

\begin{lemma}\label{ctx:two-dimensional}
Equip~$M_2(\C)$ with the normalized trace. Let~$p$ project onto~$(1,0)$ and~$q$
onto~$(\cos\theta,\sin\theta)$, where~$0\le\theta\le\pi/2$. Set~$h(t)=\sqrt t+\sqrt{1-t}$. Every
state~$\rho$ satisfies
\begin{equation}\label{ctx:uncertainty}
 h(\rho(p))+h(\rho(q))\ge1+\cos\theta+\sin\theta .
\end{equation}
Consequently
\begin{align}
 \Delta_{M_2}(p,q)&=\tfrac12(\cos\theta+\sin\theta-1),\label{ctx:qubit-Delta}\\
 D_{M_2}(p,q)&=1-\max\{\cos\theta,\sin\theta\}.\label{ctx:qubit-D}
\end{align}
Either~$W^*(p)$ or~$W^*(q)$ attains the first infimum.
\end{lemma}

\begin{proof}
For~$\theta=0,\pi/2$ the inequality follows from~$h\ge1$. Otherwise write~$u,v$ for the Bloch unit
vectors of the projections and~$n$ for the Bloch vector of the state. The first probability
is~$(1+n\cdot u)/2$ and the second is~$(1+n\cdot v)/2$. Since~$h((1+s)/2)$ decreases with~$|s|$,
projecting~$n$ onto the span of~$u,v$ and normalizing can only decrease the sum. If the projection
vanishes, use any unit vector in that plane. The resulting pure state is represented by a real unit
vector~$(\cos\phi,\sin\phi)$. The sum now equals
\begin{equation*}
 L(\phi)+L(\phi-\theta),\qquad L(t)=|\cos t|+|\sin t|.
\end{equation*}
Between consecutive points of~$(\pi/2)\mathbb Z\cup(\theta+(\pi/2)\mathbb Z)$ the second derivative
of the sum is its negative. Thus the minimum is attained at a boundary, where it
is~$1+\cos\theta+\sin\theta$.

Every abelian algebra is contained in a diagonal algebra. On the two diagonal atoms the
probabilities for each projection are complementary. The sum of the defects is
therefore~$(h(\rho(p))+h(\rho(q))-2)/2$ for the first atom state~$\rho$,
giving~\eqref{ctx:qubit-Delta} with the stated minimizers. Two commuting rank-one approximants must
coincide or be complementary. The largest eigenvalues of~$p+q$ and~$p-q$ are~$1+\cos\theta$
and~$\sin\theta$, giving respective minimum costs~$1-\cos\theta$ and~$1-\sin\theta$. Using~$0$
or~$1$ for either approximant costs at least~$1/2$. This proves~\eqref{ctx:qubit-D}.
\end{proof}

\begin{theorem}[Principal-angle formulas]\label{ctx:intrinsic-pair}
In every finite tracial algebra,
\begin{align}
 \Delta_N(p,q)&=\tfrac12\tau(S+C-1),\label{ctx:intrinsic-Delta}\\
 D_M(p,q)=D_N(p,q)&=\tau\bigl(1-\max\{S,C\}\bigr),\label{ctx:intrinsic-D}\\
 \Delta_M(p,1-p,q,1-q)&=\tau(S+C-1).\label{ctx:balanced}
\end{align}
The maximum is taken in~$Z(N)$. The context~$A_p=W^*(p,pqp+(1-p)q(1-p))$ and its analogue with~$p,q$
exchanged attain~\eqref{ctx:intrinsic-Delta} and~\eqref{ctx:balanced}. In particular,
\begin{equation}\label{ctx:ambient-pair-upper}
 \Delta_M(p,q)\le\tfrac12\tau(S+C-1).
\end{equation}
\end{theorem}

\begin{proof}
\emph{Commuting approximants.}
Set~$X=p+q-1$ and~$Y=p-q$. For commuting projections~$e,f\in M$ put~$U=e+f-1$ and~$V=e-f$.
Then~$U,V$ have values~$0,\pm1$ in their joint spectral decomposition, with~$|U|+|V|=1$ and~$UV=0$.
Expanding gives
\begin{equation*}
 \|p-e\|_2^2+\|q-f\|_2^2=1-\tau(XU+YV).
\end{equation*}
Write~$H=\max\{C,S\}$. Since~$\pm X\le C\le H$ and~$\pm Y\le S\le H$, tracing against the four joint
spectral projections gives~$\tau(XU+YV)\le\tau(H)$. This step requires no commutation of the
approximants with~$H$. For equality take
\begin{equation*}
 U=1_{\{C\ge S\}}\operatorname{sgn}X,\qquad
 V=1_{\{S>C\}}\operatorname{sgn}Y .
\end{equation*}
Each selected absolute value is at least~$1/\sqrt2$. Thus~$U^2+V^2=1$ and~$UV=VU=0$,
so~$e=(1+U+V)/2$ and~$f=(1+U-V)/2$ are commuting projections in~$N$. They
attain~\eqref{ctx:intrinsic-D}.

\emph{The four events in the ambient algebra.}
By Proposition~\ref{ctx:finite-approximation}, it suffices to prove the lower bound for a finite
context~$A\subseteq M$. For an atom~$e$ let~$\rho_e(x)=\tau(ex)/\tau(e)$. On restriction to~$N$,
this normal state is a mixture of states on the commuting summands and the matrix fibers. Indeed,
its density is~$E_N(e)/\tau(e)$, and on the matrix part one uses the trace of each positive density
matrix as the mixing weight and normalizes that matrix wherever the weight is positive. Concavity
of~$h$ and~\eqref{ctx:uncertainty} imply
\begin{equation*}
 h(\rho_e(p))+h(\rho_e(q))-2\ge\rho_e(C+S-1).
\end{equation*}
The inequality holds on the commuting summands since~$C+S=1$ there. Multiplying by~$\tau(e)$ and
summing gives exactly the required lower bound.

\emph{The pair in its own algebra.}
For abelian~$A\subseteq N$ put~$B=W^*(A,Z(N))$. For~$r=p,q$ set~$a=E_B(r)$. Testing against central
projections gives~$\Tr(a(c))=\Tr(r(c))=1$ almost everywhere on the generic part. The eigenvalues
of~$a(c)$ are therefore~$\lambda,1-\lambda$. They are interchanged for~$1-a(c)$, so the two matrices
have equal traces after applying~$t\mapsto\sqrt t-t$. On every commuting summand~$r$ is central and
both defects vanish. Thus~$\eta_B(r)=\eta_B(1-r)$. By monotonicity and the four-event bound,
\begin{equation*}
 2\bigl(\eta_A(p)+\eta_A(q)\bigr)
 \ge 2\bigl(\eta_B(p)+\eta_B(q)\bigr)\ge\tau(C+S-1).
\end{equation*}

For both reverse bounds, the pinching~$b=E_{A_p}(q)$ satisfies
\begin{equation*}
 b=C^2p+S^2(1-p),\qquad \sqrt b=Cp+S(1-p).
\end{equation*}
On every generic fiber the diagonal entries of~$b$ are~$c^2,1-c^2$, and on the commuting
summands~$b=q$. Thus~$A_p$ attains the asserted pair value. It also gives the upper
bound~\eqref{ctx:ambient-pair-upper} and twice the pair value for the four events. Exchanging~$p,q$
gives the other minimizer.
\end{proof}

\begin{remark}\label{ctx:intrinsic-scope}
The two objectives behave differently in the proof. The linear bound against~$H$ applies to any
commuting approximants in~$M$. The concavity argument involves both probabilities of each binary
measurement. Formula~\eqref{ctx:balanced} does not by itself imply equality
in~\eqref{ctx:ambient-pair-upper} for a pair without its complements.
\end{remark}

\subsection{Optimal comparison exponents}

\begin{proposition}\label{ctx:sharp-powers}
The power $1/2$ in the upper comparison
$\Delta_M(\mathbf p)\le\sqrt{mD_M(\mathbf p)}$ cannot be increased,
even for pairs in $M_2(\C)$. The power $1$ in the lower
comparison $\Delta_M(\mathbf p)\ge D_M(\mathbf p)/{(1+\sqrt2)}$ cannot
be decreased in an estimate uniform over finite tracial algebras.
Likewise, for pairs of projections, the powers $2$ and $1$ in
\begin{equation*}
 \tfrac14\|[p,q]\|_2^2\le\Delta_M(p,q)\le\|[p,q]\|_2
\end{equation*}
are optimal as uniform powers near commuting pairs.
\end{proposition}

\begin{proof}
Write~$q_\theta$ for the projection onto~$(\cos\theta,\sin\theta)$ in Lemma~\ref{ctx:two-dimensional}. As
$\theta\downarrow0$ we have
\begin{equation*}
 \Delta_M(p,q_\theta)=\tfrac12\theta+O(\theta^2),\qquad
 D_M(p,q_\theta)=\tfrac12\theta^2+O(\theta^4),\qquad
 \|[p,q_\theta]\|_2=\sin\theta\cos\theta.
\end{equation*}
Consequently, an upper bound $\Delta_M\le K D_M^\beta$ with
$\beta>1/2$, or $\Delta_M\le K\|[p,q]\|_2^\gamma$ with
$\gamma>1$, cannot hold with a uniform finite constant $K$.

For the lower powers, take
$M=M_2(\C)\oplus\C$ with
\begin{equation*}
 \tau_\varepsilon(x\oplus\lambda)
 =\varepsilon\operatorname{tr}_2(x)+(1-\varepsilon)\lambda,
 \qquad 0<\varepsilon<1,
\end{equation*}
and let $P=p\oplus1$, $Q=q_{\pi/4}\oplus1$.
These projections generate $M$. Indeed,
$(P-Q)^2=\frac12 1_{M_2}\oplus0$ distinguishes its two central
components, and the two rank-one projections generate the matrix
component. Theorem~\ref{ctx:intrinsic-pair} gives
\begin{equation*}
 \Delta_M(P,Q)=\varepsilon\frac{\sqrt2-1}{2},\qquad
 D_M(P,Q)=\varepsilon\left(1-\frac1{\sqrt2}\right),\qquad
 \|[P,Q]\|_2^2=\frac\varepsilon4.
\end{equation*}
As $\varepsilon\downarrow0$, these identities exclude any uniform
positive lower bound $\Delta_M\ge kD_M^\alpha$ with $\alpha<1$,
or $\Delta_M\ge k\|[P,Q]\|_2^\gamma$ with $\gamma<2$.
These examples establish optimality of the exponents. Optimal constants in the tuple and commutator
comparisons are not determined here.
\end{proof}

\section{Metric topology and intrinsic length}\label{sec:geometry}

Let~$\tau$ be a faithful normal semifinite trace on~$M$. Identify~$p\in V_\tau(M)$
with~$\varphi_p^\tau$ and abbreviate~$d(p,q)=d_B(\varphi_p^\tau,\varphi_q^\tau)$. Although these
states may vary continuously with the trace of the support, a rectifiable curve cannot change the
trace on any central summand. Within a component the angle distribution determines both the ambient
and the intrinsic distances.

\subsection{Metric comparison and completeness}

\begin{proposition}\label{geo:comparison}
Let $p,q$ be nonzero finite-trace projections in a semifinite tracial von
Neumann algebra. Put $\alpha=\tau(p)$, $\beta=\tau(q)$,
$f=\tau(|pq|)/\sqrt{\alpha\beta}$, and $d^2=2-2f$. Then
\begin{align}
 f&\le \sqrt{\frac{\min(\alpha,\beta)}{\max(\alpha,\beta)}},
 \label{geo:trace-ratio}\\
 \|p-q\|_2^2&\le 2\max(\alpha,\beta)(1-f^2),
 \qquad
 d^2\le\frac{\|p-q\|_2^2}{\sqrt{\alpha\beta}}.
 \label{geo:l2-comparison}
\end{align}
When $f>0$,
\begin{equation}\label{geo:log-trace}
 |\log\alpha-\log\beta|\le-2\log f.
\end{equation}
Consequently, the Bures and $L^2$ metrics are bi-Lipschitz equivalent on every
set $\{p:a\le\tau(p)\le b\}$ with $0<a\le b<\infty$.
\end{proposition}

\begin{proof}
Write $c=\tau(|pq|)$ and $b_0=\tau(pq)=\tau(|pq|^2)$.
The positive contractions $|pq|\le q$ and $|qp|\le p$ have equal traces,
so $c\le\min(\alpha,\beta)$. This proves~\eqref{geo:trace-ratio}.
Cauchy--Schwarz in both corners gives
$c^2\le\min(\alpha,\beta)b_0$. Therefore
\begin{equation*}
 \|p-q\|_2^2=\alpha+\beta-2b_0
 \le 2\max(\alpha,\beta)(1-f^2).
\end{equation*}
Since $b_0\le c$ and $\alpha+\beta\ge2\sqrt{\alpha\beta}$,
\begin{equation*}
 \|p-q\|_2^2
 \ge2\sqrt{\alpha\beta}-2c
 =\sqrt{\alpha\beta}\,d^2.
\end{equation*}
Taking logarithms in~\eqref{geo:trace-ratio} proves~\eqref{geo:log-trace}. Finally,
$1-f^2\le2(1-f)=d^2$ gives the asserted
metric comparison, with constants depending only on $a,b$.
\end{proof}

\begin{theorem}[Completeness]\label{geo:complete}
For a faithful normal semifinite trace~$\tau$ on~$M$, the space~$\LL_{\mathrm f}(M,\tau)$ of
normalized projection states is complete in the Bures metric.
\end{theorem}

\begin{proof}
Let $(p_n)$ be Bures-Cauchy and set $\alpha_n=\tau(p_n)$.
For sufficiently large $m,n$, their fidelity is positive and tends uniformly
to one. Equation~\eqref{geo:log-trace} shows that $(\log\alpha_n)$ is Cauchy.
Hence $\alpha_n\to\alpha\in(0,\infty)$. By~\eqref{geo:l2-comparison}, $(p_n)$ is Cauchy in $L^2(M,\tau)$.
Let $a$ be its $L^2$ limit. Take a subnet converging weak-star to a positive contraction~$b\in M$.
For any finite-trace projection~$e$ and~$Y\in L^2$, we have~$Ye\in L^1\cap L^2$ by H\"older's
inequality. Testing the subnet against~$Ye$ gives~$\langle be,Y\rangle_2=\langle ae,Y\rangle_2$.
Thus~$be=ae$. As~$e\uparrow1$, normality gives~$\tau(bb^*)=\sup_e\tau(beb^*)\le\|a\|_2^2$,
whence~$b=a$ in~$L^2$.
Multiplication is continuous in $L^2$ on uniformly bounded sets, so
$p_n^2=p_n$ implies $a^2=a$. Moreover,
$\tau(a)=\|a\|_2^2=\lim_n\alpha_n=\alpha>0$.
The second inequality in~\eqref{geo:l2-comparison} now gives
$d(p_n,a)\to0$.
\end{proof}

\subsection{Rectifiable components}

A projection of finite trace defines a finite positive normal functional on the center,
\begin{equation*}
 \mu_p(z)=\tau(zp),\qquad z\in Z(M).
\end{equation*}
In a finite tracial algebra with normalized center-valued trace~$T$, this functional has
density~$T(p)$ relative to~$\tau|_{Z(M)}$. The functional formulation also works when the trace of
the identity is infinite.

\begin{lemma}\label{geo:centre-holder}
For~$p,q\in V_\tau(M)$ with~$\alpha=\tau(p)$ and~$\beta=\tau(q)$,
\begin{equation}\label{geo:centre-estimate}
 \|\mu_p-\mu_q\|_{Z(M)_*}
 \le\alpha+\beta-2\tau(|pq|)
 \le\max(\alpha,\beta)d(p,q)^2.
\end{equation}
In particular,~$|\tau(p)-\tau(q)|\le\max(\alpha,\beta)d(p,q)^2$.
\end{lemma}

\begin{proof}
By polar decomposition, the functionals~$z\mapsto\tau(z|pq|)$ and~$z\mapsto\tau(z|qp|)$ on the
center coincide. Their common value~$\lambda$ is dominated by both~$\mu_q$ and~$\mu_p$. Apply the
triangle inequality to~$(\mu_p-\lambda)-(\mu_q-\lambda)$ and evaluate the positive functionals
at~$1$. This proves the first bound. For~$\alpha\ge\beta$ put~$c=\tau(|pq|)\le\beta$. Subtracting
the middle term from the last one gives
\begin{equation*}
 \alpha-\beta-2c\bigl(\sqrt{\alpha/\beta}-1\bigr)
 \ge(\sqrt\alpha-\sqrt\beta)^2\ge0.
\end{equation*}
The other case follows by symmetry, and evaluation at~$1$ gives the scalar bound.
\end{proof}

\begin{theorem}[Rectifiable components]\label{geo:components}
For~$p,q\in V_\tau(M)$, the following are equivalent.
\begin{enumerate}
\item Their normalized states can be joined in~$\LL_{\rm f}(M,\tau)$ by a continuous curve of finite Bures length.
\item $\mu_p=\mu_q$.
\item $p\sim q$.
\item $p$ and~$q$ are unitarily conjugate in~$M$.
\end{enumerate}
In a semifinite factor the components are exactly the sets of fixed positive finite trace.
\end{theorem}

\begin{proof}
Let~$p(s)$ be a rectifiable curve of length~$L$ on a compact interval. By~\eqref{geo:log-trace}, its
trace is continuous and has finite maximum~$B$. For any partition of a subinterval,
write~$d_j=d(p(s_j),p(s_{j-1}))$. Then~\eqref{geo:centre-estimate} gives
\begin{equation*}
 \sum_j\|\mu_{p(s_j)}-\mu_{p(s_{j-1})}\|
 \le B\sum_jd_j^2\le BL\max_j d_j .
\end{equation*}
Uniform continuity makes the last expression tend to zero with the mesh. This proves~\textup{(ii)}.

For the comparison of projections, choose a partial isometry~$v$ maximal under extension
with~$v^*v\le p$ and~$vv^*\le q$. Such a choice exists by taking strong limits along chains. The
remainders~$p'=p-v^*v$ and~$q'=q-vv^*$ have orthogonal central supports. Indeed, any nonzero element
of~$q'Mp'$ would yield a further partial isometry by polar decomposition. If~$q'Mp'=0$, then~$q'$ is
orthogonal to the join of the unitary conjugates of~$p'$, which is its central support. Since
equivalent projections have identical functionals on the center,~\textup{(ii)}
gives~$\mu_{p'}=\mu_{q'}$. Evaluation on those disjoint supports and faithfulness force both
remainders to vanish.

Conversely, equivalence implies~$\mu_p=\mu_q$ by traciality. Put~$r=p\vee q$, which has finite trace
by Lemma~\ref{rig:finite-projection-density}. The preceding argument gives~$r-p\sim r-q$, since
their central functionals agree. The two partial isometries sum to a unitary in~$rMr$ taking~$p$
to~$q$, and adding~$1-r$ gives~\textup{(iv)}.

Finally, write an implementing unitary as~$e^{ih}$ for bounded~$h=h^*$. The path~$e^{ish}pe^{-ish}$
is Lipschitz in~$L^2$, since~$p\in L^2$ and the exponential is norm Lipschitz on bounded parameter
intervals. Its trace is constant, so~\eqref{geo:l2-comparison} gives finite Bures length.
\end{proof}

\begin{example}\label{geo:abelian-path}
In $M=L^\infty([0,1])$ with the integral trace, let
$p_t=1_{[0,t]}$ for~$t\in[a,b]$, where~\mbox{$0<a<b\le1$}. Then
\begin{equation*}
 d(p_s,p_t)^2=2-2\sqrt{\frac{\min(s,t)}{\max(s,t)}}.
\end{equation*}
The path is continuous. Since all unitary orbits are singletons, Theorem~\ref{geo:components} gives
infinite length on every nondegenerate subinterval.
\end{example}

\subsection{Metric derivatives and the Bures tensor}

On a unitary orbit $\mathcal O_p$ with $\tau(p)=t>0$, the bounded tangent
vectors are the self-adjoint operators $X$ satisfying
\begin{equation}\label{geo:tangent}
 pXp=(1-p)X(1-p)=0.
\end{equation}
Indeed, differentiation of~$p^2=p$ gives these equations, and conversely~$X=[[X,p],p]$ for such~$X$,
so conjugation by~$\exp(s[X,p])$ realizes it. Every such bounded~$X$ lies in~$L^1\cap L^2$,
since~$X=pX+Xp$ and~$p$ has finite trace. For a norm-differentiable projection curve of trace~$t$,
any two difference quotients at the same base point are supported on a join of trace at most~$3t$.
They are therefore Cauchy in~$L^1$ and~$L^2$ as their steps tend to zero. Testing on finite-trace
corners identifies both limits with the norm derivative.

\begin{proposition}\label{geo:metric-derivative}
Let $q_h$ be projections of trace $t$ with
$(q_h-p)/h\to X$ in $L^2$ as $h\to0$. Then $X$ satisfies~\eqref{geo:tangent} in $L^2$, and
\begin{equation}\label{geo:metric-speed}
 \lim_{h\to0}\frac{d(p,q_h)}{|h|}
 =\frac{\|X\|_2}{\sqrt{2t}}.
\end{equation}
Consequently, the weak Riemannian tensor on every operator-norm smooth unitary
orbit is
\begin{equation}\label{geo:tensor}
 g_p(X,Y)=\frac{\operatorname{Re}\tau(XY)}{2t}.
\end{equation}
Every Bures-rectifiable curve, parametrized by arclength, is $L^2$-absolutely
continuous, and its Bures length is
\begin{equation}\label{geo:length}
 L_B(p(\cdot))=\frac1{\sqrt{2t}}\int\|\dot p(s)\|_2\,ds.
\end{equation}
\end{proposition}

\begin{proof}
Put~$D_h=(q_h-p)/h$. Multiplication on the left by~$q_h-p$ converges strongly to zero on~$L^2$.
Indeed, for~$Y\in L^2$ and~$Y_0\in M\cap L^2$,
\begin{equation*}
 \|(q_h-p)Y\|_2\le2\|Y-Y_0\|_2+\|q_h-p\|_2\|Y_0\|.
\end{equation*}
Approximate~$Y$ by~$Y_0$ and use~$\|q_h-p\|_2\to0$. Applying this to~$X$ and using~$D_h\to X$
gives~$\|(q_h-p)D_h\|_2\to0$.
Differentiating $q_h^2=q_h$ in $L^2$ therefore yields $pX+Xp=X$,
which is equivalent to~\eqref{geo:tangent}.

Let $C_h=(pq_hp)^{1/2}$ in the corner $pMp$. The exact identity
\begin{equation}\label{geo:local-identity}
 d(p,q_h)^2-\frac{\|p-q_h\|_2^2}{2t}
 =\frac{\tau((p-C_h)^2)}{t}
\end{equation}
follows by expansion. Since $0\le C_h\le p$,
\begin{equation*}
 0\le\tau((p-C_h)^2)
 \le\tau((p-C_h^2)^2)
 \le\tau((p-q_h)^4).
\end{equation*}
Here $p-C_h^2=p(p-q_h)^2p$, and compression is contractive for
the $L^2$ norm. Finally,
\begin{equation*}
 h^{-2}\tau((p-q_h)^4)
 =\|(q_h-p)D_h\|_2^2\longrightarrow0.
\end{equation*}
Dividing~\eqref{geo:local-identity} by $h^2$ proves~\eqref{geo:metric-speed}. Polarization
gives~\eqref{geo:tensor}.

An arclength parametrization is Bures-Lipschitz and has constant
central functional by~Theorem~\ref{geo:components}. Equation~\eqref{geo:l2-comparison}
makes it Lipschitz into the Hilbert space $L^2(M,\tau)$, hence differentiable
almost everywhere. Formula~\eqref{geo:metric-speed} identifies its metric
derivative. Integrating the metric derivative gives~\eqref{geo:length}, by the length formula for
absolutely continuous metric
curves~\cite[Section~1.1]{AmbrosioGigliSavare2008}.
\end{proof}

For a bounded tangent~$X$, the density derivative is~$X/t$. Since~$pX+Xp=X$, a symmetric logarithmic
derivative is~$2X$. The corresponding Fisher form on the diagonal is~$4\tau(pX^2)/t=2\tau(X^2)/t$,
as the two diagonal blocks of~$X^2$ have equal trace. Thus this convention gives~$4g$, in agreement
with the matrix normalization
in~\cite{BraunsteinCaves1994StatisticalDistance,PetzSudar1996GeometriesQuantumStates}.

\subsection{The intrinsic distance}

The endpoints of a path lie in the finite corner~$(p\vee q)M(p\vee q)$, but the intermediate
projections may leave it. To obtain a lower bound valid for every path, we pass to the product of
the moving symmetry and the initial symmetry. This reduces the problem to a unitary length estimate.
For the corresponding~$L^2$ geometry in type~$II_1$ algebras
see~\cite{Andruchow2005,AndruchowRecht2006}. We give the estimate for absolutely continuous paths in
the semifinite setting.

\begin{lemma}[Unitary length]\label{geo:unitary}
Let~$u(s)$ be a path of unitaries with~$u(0)=1$ such that~$u(s)-1$ is absolutely continuous
in~$L^2(M,\tau)$ on~$[0,1]$. Then
\begin{equation}\label{geo:unitary-lower}
 \|\Arg(u(1))\|_2\le\int_0^1\|\dot u(s)\|_2\,ds .
\end{equation}
Here~$\Arg$ takes values in~$(-\pi,\pi]$. The exponential path with generator~$i\Arg(u(1))$ attains equality.
\end{lemma}

\begin{proof}
Set~$A=|\Arg(u(1))|$. Since~$A\le(\pi/2)|u(1)-1|$, we have~$A\in L^2$. Partition~$[\varepsilon,\pi]$
into disjoint intervals~$I_j$ with lower endpoints~$a_j$, where~$0<\varepsilon<\pi$. Each nonzero
spectral projection~$E_j=1_{I_j}(A)$ has finite trace, since~$A\ge\varepsilon E_j$. The
curve~$u(s)E_j$ lies on the real Hilbert sphere of radius~$\sqrt{\tau(E_j)}$ in~$L^2$. The cosine of
its endpoint angle is
\begin{equation*}
 \frac{\operatorname{Re}\tau(u(1)E_j)}{\tau(E_j)}
 =\frac{\tau((\cos A)E_j)}{\tau(E_j)}\le\cos a_j .
\end{equation*}
The length on a sphere is at least the radius times the endpoint angle. This follows by summing the
angular triangle inequality over fine partitions, since the ratio of arc to chord tends to one.
Hence~$\int_0^1\|\dot u(s)E_j\|_2\,ds\ge a_j\sqrt{\tau(E_j)}$. Minkowski's inequality and
orthogonality of the right supports give
\begin{equation*}
 \left(\sum_j a_j^2\tau(E_j)\right)^{1/2}
 \le\int_0^1\left(\sum_j\|\dot u(s)E_j\|_2^2\right)^{1/2}ds
 \le\int_0^1\|\dot u(s)\|_2\,ds.
\end{equation*}
Refine the partition and let~$\varepsilon\downarrow0$. Spectral integration
gives~\eqref{geo:unitary-lower}. For~$K=\Arg(u(1))$, we have~$|e^{isK}-1|\le |s|A$ and the~$L^2$
derivative is~$iKe^{isK}$. The resulting path has constant speed~$\|A\|_2$, proving attainment.
\end{proof}

We use a direct rotation in the sense of the two-projection construction
of~\cite{Halmos1969,Andruchow2021}. Its generator is supported on~$p\vee q$.

\begin{lemma}[Direct rotation]\label{geo:rotation}
If $p,q\in V_\tau(M)$ and~$\mu_p=\mu_q$, there is $Z\in (p\vee q)M(p\vee q)$ with
\begin{equation*}
 Z^*=-Z,\qquad pZp=(1-p)Z(1-p)=0,\qquad
 \|Z\|\le\frac\pi2,\qquad e^Zpe^{-Z}=q.
\end{equation*}
For $\Theta=\arccos((pqp)^{1/2})\in pMp$ one has
\begin{equation}\label{geo:z-norm}
 \|Z\|_2^2=2\tau(\Theta^2),\qquad
 (2q-1)(2p-1)=e^{2Z}.
\end{equation}
\end{lemma}

\begin{proof}
Decompose the pair by the four projections
$e_{11}=p\wedge q$, $e_{10}=p\wedge q^\perp$,
$e_{01}=p^\perp\wedge q$, and $e_{00}=p^\perp\wedge q^\perp$,
and their common orthogonal complement. On the latter, the two-projection
decomposition has the form
\begin{equation*}
 p=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 q=\begin{pmatrix}C^2&CS\\CS&S^2\end{pmatrix},\qquad
 S=(1-C^2)^{1/2}.
\end{equation*}
The block identification is implemented by the polar decomposition of
$(1-p)qp$ on its full supports, so the identification is internal to $M$.
Set $\theta=\arccos C$ and
$Z=\left(\begin{smallmatrix}0&-\theta\\\theta&0\end{smallmatrix}\right)$
on this part. On $e_{11}+e_{00}$ set $Z=0$.
The generic restrictions of~$p,q$ are equivalent, as is seen by applying the rotation just
constructed. Subtracting their central functionals and that of~$e_{11}$ from~$\mu_p=\mu_q$
gives~$\mu_{e_{10}}=\mu_{e_{01}}$. Thus~$e_{10}\sim e_{01}$ by Theorem~\ref{geo:components} when
they are nonzero, and they vanish together otherwise. If $v^*v=e_{10}$ and $vv^*=e_{01}$,
put $Z=(\pi/2)(v-v^*)$ on their sum.
Direct exponentiation verifies all asserted properties. Each nonzero
angle occurs once on the $p$ side and once on its paired complement,
giving the trace identity. Finally $2p-1$ anticommutes with $Z$, which
gives the second identity in~\eqref{geo:z-norm}.
\end{proof}

\begin{theorem}[Intrinsic Bures distance]\label{geo:intrinsic}
Let $d_{\mathrm{len}}$ be the extended length distance obtained by taking
the infimum of Bures lengths of continuous rectifiable projection paths.
If $\mu_p\ne\mu_q$, then $d_{\mathrm{len}}(p,q)=\infty$.
If $\mu_p=\mu_q$ and $t=\tau(p)$, then
\begin{equation}\label{geo:intrinsic-formula}
 d_{\mathrm{len}}(p,q)
 =\left[\frac{\tau(\Theta^2)}{t}\right]^{1/2},
 \qquad \Theta=\arccos((pqp)^{1/2})\in pMp.
\end{equation}
A minimizing path is $p(s)=e^{sZ}pe^{-sZ}$ with $Z$ as in~Lemma~\ref{geo:rotation}.
\end{theorem}

\begin{proof}
The first assertion is~Theorem~\ref{geo:components}.
For a rectifiable path with endpoints $p,q$, take its arclength
parametrization and rescale the parameter to $[0,1]$. A constant path
requires no rescaling. Define $u(s)=(2p(s)-1)(2p-1)$.
Then~$u(s)-1=2(p(s)-p)(2p-1)$ is absolutely continuous in~$L^2$, $u(0)=1$, $u(1)=(2q-1)(2p-1)$, and
$\|\dot u(s)\|_2=2\|\dot p(s)\|_2$ almost everywhere.
By~Lemmas~\ref{geo:unitary} and~\ref{geo:rotation},
\begin{equation*}
 \int\|\dot p(s)\|_2\,ds
 \ge\tfrac12\|\Arg(e^{2Z})\|_2
 =\|Z\|_2.
\end{equation*}
The last equality follows from $\|Z\|\le\pi/2$, including the endpoint
spectral values. Formula~\eqref{geo:length} gives the required lower bound.
On the rotation path, $\|\dot p(s)\|_2=\|[Z,p]\|_2=\|Z\|_2$ because
$Z$ is codiagonal. It therefore attains the bound, and~\eqref{geo:z-norm}
yields~\eqref{geo:intrinsic-formula}.
\end{proof}

\begin{corollary}[Three distances]\label{geo:three-distances}
For $\mu_p=\mu_q$,
\begin{equation}\label{geo:three}
 d_B(\varphi_p,\varphi_q)
 \le \arccos F(\varphi_p,\varphi_q)
 \le \ds(p,q)
 \le\frac{\pi}{2\sqrt2}\,d_B(\varphi_p,\varphi_q).
\end{equation}
Equality in the second inequality holds exactly when~$\Theta$ is a scalar multiple of~$p$.
Equality in the last holds exactly when~$p$ and~$q$ commute. In $M_n(\C)$, for rank-$k$ projections with
principal angles $\theta_1,\ldots,\theta_k$,
\begin{equation*}
 d_B^2=2-\frac2k\sum_{j=1}^k\cos\theta_j,\qquad
 \arccos F=\arccos\!\left(\frac1k\sum_{j=1}^k\cos\theta_j\right),\qquad
 d_{\mathrm{len}}^2=\frac1k\sum_{j=1}^k\theta_j^2.
\end{equation*}
\end{corollary}

\begin{proof}
The first inequality is $2\sin(u/2)\le u$ for $0\le u\le\pi/2$.
The function~$s\mapsto\cos\sqrt{s}$ is strictly convex on~$[0,\pi^2/4]$. Indeed its second
derivative at~$s=y^2>0$ is~$(\sin y-y\cos y)/(4y^3)>0$, since the numerator vanishes at zero and has
derivative~$y\sin y$. Jensen's inequality for the spectral distribution of~$\Theta^2$ under the
normalized corner trace~$\tau/t$ gives
\begin{equation*}
 F(\varphi_p,\varphi_q)
 =\frac{\tau(\cos\Theta)}t
 \ge\cos\!\left(\sqrt{\frac{\tau(\Theta^2)}t}\right).
\end{equation*}
Strict convexity and faithfulness give the stated scalar condition. In the other direction, the
chord joining the endpoints gives~$\cos\sqrt{s}\le 1-4s/\pi^2$, with equality only at the endpoints.
Taking the corner trace yields~$F\le1-4\ds(p,q)^2/\pi^2$, which proves the last inequality.
Equality holds precisely when~$\Theta$ is supported spectrally on~$\{0,\pi/2\}$, or equivalently
when~$pqp$ is a projection. Since
\begin{equation*}
 pqp-(pqp)^2=((1-p)qp)^*((1-p)qp),
\end{equation*}
this means exactly that~$p$ and~$q$ commute. The matrix formulas follow from the eigenvalues
of~$\Theta$.
\end{proof}

\begin{example}[Equal fidelity and different lengths]\label{geo:closing-example}
Return to the two pairs in the introduction. Split~$\C^4$ into two orthogonal planes. In each
plane let~$p$ project onto the first coordinate and let~$q$ project onto a line at angle~$\theta_j$
to that coordinate. The angle lists~$(0,\pi/2)$ and~$(\pi/3,\pi/3)$ both give Bures distance one.
At this fixed fidelity the two pairs attain opposite extremes in~\eqref{geo:three}. In the first
pair the projections commute and the intrinsic distance is maximal, equal to~$\pi/(2\sqrt2)$.
In the second the angles agree and the intrinsic distance is minimal, equal to~$\pi/3$.
Concentrating the rotation in one plane costs more length than distributing it equally between
the two.
\end{example}

\end{document}